\documentclass[11pt]{article}

\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype}
\usepackage[margin=0.92in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs,array,enumitem,float,afterpage,needspace,placeins}
\usepackage{tikz}
\usepackage{pgfplots}
\pgfplotsset{compat=1.18}
\usetikzlibrary{arrows.meta,shapes.geometric,positioning,calc,decorations.pathreplacing}
\usepgfplotslibrary{fillbetween}
\usepackage[colorlinks=true,urlcolor=blue,linkcolor=black,citecolor=black]{hyperref}

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}
\newtheorem{proposition}{Proposition}[section]
\newtheorem{lemma}[proposition]{Lemma}
\newtheorem{corollary}[proposition]{Corollary}
\newtheorem{conjecture}[proposition]{Conjecture}
\newtheorem{problem}[proposition]{Open Problem}

\theoremstyle{definition}

\newtheorem{example}[proposition]{Example}

\theoremstyle{remark}
\newtheorem{remark}[proposition]{Remark}

\numberwithin{equation}{section}

\DeclareMathOperator{\tr}{tr}
\DeclareMathOperator{\trunc}{trunc}
\DeclareMathOperator{\GL}{GL}
\DeclareMathOperator{\SL}{SL}
\DeclareMathOperator{\coker}{coker}
\DeclareMathOperator{\SNF}{SNF}
\DeclareMathOperator{\Frac}{Frac}
\DeclareMathOperator{\spec}{spec}
\DeclareMathOperator{\rank}{rank}
\DeclareMathOperator{\Poly}{Poly}

\title{\vspace{-2.8em}\textbf{The Boyle--Handelman (1993) generalized spectral conjecture holds over subfields for repeated non-real and negative-real Jordan blocks}}
\author{Dave Goel}
\date{}

\usepackage{xurl}
\begin{document}
\maketitle
\thispagestyle{empty}
\enlargethispage{26pt}
\vspace{-26pt}
\begin{center}
\small \href{https://doi.org/10.5281/zenodo.24970313}{December 7, 2026}\footnotemark[1] \textperiodcentered{} \href{https://mathpreprints.org/QBLNR.MIBRN}{mathpreprints.org/QBLNR.MIBRN}
\end{center}
\vspace{-10pt}

\begin{abstract}
The Boyle--Handelman (1993) generalized spectral conjecture asks which matrices over a real subring are shift equivalent---or, over a subfield, have nonsingular parts similar---to a primitive nonnegative matrix of unrestricted dimension. Boyle and Handelman settled all-real spectra over the reals in 1993, leaving mixed spectra with repeated Jordan blocks---including all repeated non-real complex blocks---open even over the reals. Over every real subfield, we prove the conjecture whenever every eigenvalue with multiple Jordan blocks is negative real or non-real complex, and over every dense unital subring we settle all matrices with cyclic shift-equivalence module. Primitive block substitution further realizes repeated positive real blocks whenever the Perron root exceeds the sum of their minimal Perron thresholds. Over subrings without a multiplicative identity, we prove that each elementary symmetric function of the nonzero eigenvalues lies in the corresponding power of the ring, characterize spectra over discrete and principal scaled subrings, and construct primitive realizations over a non-principal Dedekind ideal.\footnotemark[2]
\end{abstract}
\footnotetext[1]{\raggedright Public chronology (UTC; \href{https://github.com/david44hello/paper_boyle-handelman-1993-generalized-spectral-conjecture/tree/main/timestamps}{timestamp proofs} on GitHub):
\begin{itemize}[leftmargin=1.05em,topsep=0.5pt,itemsep=0.2pt,parsep=0pt]\raggedright
\item \textbf{2026-12-08, 10:10 UTC} --- v1.13: \href{https://doi.org/10.5281/zenodo.24970313}{doi:10.5281/zenodo.24970313} (latest \href{https://doi.org/10.5281/zenodo.24970312}{24970312}) $\cdot$ \href{https://github.com/david44hello/paper_boyle-handelman-1993-generalized-spectral-conjecture/tree/v1.13}{GitHub v1.13} $\cdot$ \href{https://hexagonmath.org/2612.00797}{Hexagon 2612.00797}
\item \textbf{2026-12-20, 19:34 UTC} --- v2: \href{https://doi.org/10.5281/zenodo.25460811}{doi:10.5281/zenodo.25460811} $\cdot$ \href{https://github.com/david44hello/paper_boyle-handelman-1993-generalized-spectral-conjecture/tree/v2}{GitHub v2}
\item \textbf{2026-12-23, 03:32 UTC} --- v3: \href{https://doi.org/10.5281/zenodo.25550724}{doi:10.5281/zenodo.25550724} $\cdot$ \href{https://github.com/david44hello/paper_boyle-handelman-1993-generalized-spectral-conjecture/tree/v3}{GitHub v3}
\end{itemize}}
\footnotetext[2]{\raggedright Lean~4 source: \url{https://github.com/david44hello/paper_boyle-handelman-1993-generalized-spectral-conjecture/tree/v2.03/lean} (checked with \texttt{lake comparator} using \texttt{nanoda}~0.4.32; Palomar entry \texttt{PALOMAR-2026-12-11-000063} v1 at \url{https://palomar-registry.org/entry?id=PALOMAR-2026-12-11-000063&version=1} registers 6 selected statements, covering Theorems~1--3, Corollary~4.6, and parts~(2)--(3) of~Theorem~4, on tag \url{https://github.com/david44hello/paper_boyle-handelman-1993-generalized-spectral-conjecture/tree/v2.03/lean} ). All 25 checked statements (Theorem~1 on shift equivalence and cyclic Laurent cokernel over dense unital subrings and strong shift equivalence and similarity of nonsingular parts over subfields, Theorems~2 and~3, parts~(1)--(3) of~Theorem~4 with discrete reduction and necessity in~(1), Lemmas~3.1--3.2, 4.1, 5.2, and~A.1, Propositions~4.3, 4.7, and~5.1, Corollaries~4.4--4.6, Remarks~3.3, 4.2, 4.6, and~4.8, and Examples~5.3 and~6.1--6.2) are proved unconditionally using only Lean's three standard axioms. The Boyle--Schmieding nonfield lift~\cite{BoyleSchmieding2016} and Dedekind-domain coincidence~\cite{BoyleHandelman1993} in~Theorem~1, integer sufficiency~\cite{KimOrmesRoush2000} in~Theorem~4(1), the nonprincipality and Dedekind status of the ideal in Example~5.3, Open Problem~7.1, and Conjecture~7.2 are not formalized in Lean.}
\setcounter{footnote}{2}

\vspace*{-0.6em}
\section{Introduction}
\label{sec:intro}

\afterpage{
\begin{figure}[p]
  \centering
  \resizebox{\textwidth}{!}{\input{figures/fig1_before_after.tex}}
  \caption{\textbf{Before and after this paper.}
  \emph{Panel (a):} Status of the Boyle--Handelman (1993) Generalized Spectral Conjecture \cite{BoyleHandelman1993,BoyleSchmieding2024} on the punctured open unit disk $0 < |z| < 1$ (plotting normalized nonzero eigenvalues $\lambda/\lambda_1$ of geometric multiplicity at least~$2$, where $\lambda_1$ is the Perron root). Before this paper, \cite{BoyleHandelman1993} settled all-real spectra over $\mathbb{R}$ (green dashed real axis on left, plus restricted dense-ring all-real cases), leaving mixed spectra with repeated non-real complex eigenvalues open even over $\mathbb{R}$. Over every subfield $K \subseteq \mathbb{R}$ (right), Theorem~\ref{thm:derog} settles every spectrum whose multiple-block eigenvalues lie in the non-real open disk or $(-1, 0)$ (dark green; Example~\ref{ex:complex_cert} at $\pm i/2.1$), while Theorem~\ref{thm:prepeel} and Corollary~\ref{cor:large_perron} settle large-Perron positive-real regimes (schematically small $\lambda/\lambda_1 < 1/2$ near~$0$, dark green), isolating the low-Perron positive-real frontier toward~$1$ (Remark~\ref{rem:frontier}, gray dashed).
  \emph{Panel (b):} Degree-$2$ nonzero spectra $p_\Lambda(t) = t^2 - e_1 t + e_2$ over the non-unital subring $\mathcal{R} = 2\mathbb{Z}[\sqrt{2}]$ on the integer slice $2\mathbb{Z} \times 2\mathbb{Z}$, showing the Perron boundary $e_2 = e_1^2/4$ (gray region and axes fail Perron Condition~(1)). The naive unital condition $e_m \in \mathcal{R}$ (left) admits the unrealizable polynomial $t^2 - 2t - 2$ at $(2, -2)$ despite positive traces $s_n > 0$ (Proposition~\ref{prop:graded}). Proposition~\ref{prop:graded} and Theorem~\ref{thm:nonunital}(2) (right) eliminate every Perron-admissible point with $e_2 \equiv 2 \pmod{4}$ (red hollow circles) and realize every Perron-admissible point in $2\mathbb{Z} \times 4\mathbb{Z}$ (dark green dots; see Table~\ref{tab:before_after} for discrete, principal, and non-principal subrings).}
  \label{fig:before_after}
\end{figure}
\clearpage
}

In our simultaneously posted companion preprint \cite{Goel2026BH1} (not yet refereed), we proved the Boyle--Handelman (1991) Spectral Conjecture \cite{BoyleHandelman1991}---that the Perron, coefficient, and trace conditions (Conditions~(1)--(3) below) characterize all nonzero spectra of primitive nonnegative matrices---for every unital subring $\mathcal{R} \subset \mathbb{R}$ with $\mathcal{R} \neq \mathbb{Z}$ (completing the eigenvalue characterization alongside Kim, Ormes, and Roush \cite{KimOrmesRoush2000} for $\mathcal{R} = \mathbb{Z}$) and showed that the universal trace scaling exponent equals~$1$. For any subring $\mathcal{R} \subset \mathbb{R}$, write $\mathcal{R}_{\ge 0} := \mathcal{R} \cap [0, \infty)$ and $\mathcal{R}_+ := \mathcal{R} \cap (0, \infty)$. Recall that a $d \times d$ matrix $A$ over $\mathcal{R}_{\ge 0}$ is \emph{primitive} if $A^m > 0$ entrywise for some integer $m \ge 1$ (equivalently, $A$ is the adjacency matrix of an aperiodic strongly connected weighted directed graph, where $\tr(A^n)$ counts weighted closed walks of length $n$). Its \emph{nonsingular part} is the restriction of $A$ to the invariant subspace $\operatorname{im}(A^d)$ (equivalently, over $\mathbb{C}$, the direct sum of its Jordan blocks for nonzero eigenvalues; over a subfield $K \subseteq \mathbb{R}$, shift equivalence is $K$-similarity of nonsingular parts, allowing arbitrary nilpotent Jordan blocks in unrestricted dimension). A nonsingular matrix (or the nonsingular part of a matrix) is \emph{derogatory} if some nonzero eigenvalue has geometric multiplicity at least~$2$ (at least two Jordan blocks for the same eigenvalue), and \emph{nonderogatory} otherwise.

Two fundamental questions arise immediately beyond eigenvalues over unital subrings: first, over subfields, which Jordan canonical forms occur as the nonsingular part of a primitive nonnegative matrix of unrestricted dimension (and, over general unital subrings, which shift-equivalence classes contain one); and second, how does spectral realization change when the entry ring $\mathcal{R} \subset \mathbb{R}$ lacks a multiplicative identity ($1 \notin \mathcal{R}$)?

\clearpage
Two elementary principles govern both answers. For any subfield $K \subseteq \mathbb{R}$ and $a \in K_+$, Poincar\'e's positivity lemma turns any polynomial in $1 + tK[t]$ with no positive real roots into one with strictly positive coefficients upon multiplication by $(1 + at)^M$ for large $M$. Choosing $a$ small keeps the added root $-1/a$ well outside the reciprocal spectral disk, yielding Theorem~\ref{thm:derog} and isolating the positive-real frontier. In the non-unital setting, dropping $1 \in \mathcal{R}$ prevents standard weight-$1$ graph constructions and forces the $m$-th elementary symmetric function of the nonzero eigenvalues to lie in the $m$-th ring power $\mathcal{R}^m := \operatorname{span}_{\mathbb{Z}}\{r_1 \cdots r_m : r_i \in \mathcal{R}\}$ (Proposition~\ref{prop:graded} and Theorem~\ref{thm:nonunital}).

For a finite tuple $\Lambda = (\lambda_1, \dots, \lambda_k)$ ($k \ge 1$) of nonzero complex numbers, set
\begin{gather*}
  p_\Lambda(t) := \prod_{j=1}^k (t - \lambda_j) = t^k + \sum_{m=1}^k (-1)^m e_m(\Lambda) t^{k-m}, \\
  q_\Lambda(t) := \prod_{j=1}^k (1 - \lambda_j t) = t^k p_\Lambda(t^{-1}),
  \qquad
  s_n(\Lambda) := \sum_{j=1}^k \lambda_j^n.
\end{gather*}
By Perron--Frobenius theory and the walk-counting identity $s_n(\Lambda) = \tr(A^n)$, any primitive matrix $A$ over a unital subring $\mathcal{R} \subset \mathbb{R}$ must satisfy three necessary spectral conditions:
\begin{enumerate}[label=(\arabic*), leftmargin=2.4em, itemsep=1pt, topsep=3pt]
  \item \emph{Perron Condition:} $\Lambda$ has a unique element of strictly maximal modulus, which is positive real ($\lambda_1 > \max_{2 \le j \le k} |\lambda_j|$);
  \item \emph{Coefficients Condition:} $p_\Lambda(t) \in \mathcal{R}[t]$ (equivalently $q_\Lambda(t) \in 1 + t\mathcal{R}[t]$);
  \item \emph{Trace Condition:} for all integers $n, m \ge 1$, $s_n(\Lambda) \ge 0$ and $s_n(\Lambda) > 0 \implies s_{nm}(\Lambda) > 0$.
\end{enumerate}

The first question is the \emph{Boyle--Handelman (1993) Generalized Spectral Conjecture} (GSC) \cite{BoyleHandelman1993}, featured in Boyle's AMS open-problems collection \cite{Boyle2008}, Boyle and Schmieding \cite{BoyleSchmieding2016}, and their LMS survey \cite[\S4.11, Conjectures~4.11.1--4.11.3]{BoyleSchmieding2024}. Over any subfield $K \subseteq \mathbb{R}$, the real and subfield GSC \cite[Conjecture~4.11.1]{BoyleSchmieding2024} asks whether every nonsingular matrix $B \in M_k(K)$ whose eigenvalues satisfy Conditions~\textup{(1)--(3)} is similar over $K$ to the nonsingular part of a primitive matrix $A \in M_D(K_{\ge 0})$ for some $D \ge k$.

Over an arbitrary commutative unital ring $\mathcal{R}$, the matrix-equivalence formulation is governed by \emph{shift equivalence} (\textup{SE-}$\mathcal{R}$: $A R = R B$, $B S = S A$, $R S = A^\ell$, $S R = B^\ell$ for some $\ell \ge 1$ and matrices $R, S$ over $\mathcal{R}$) and \emph{strong shift equivalence} (\textup{SSE-}$\mathcal{R}$: the equivalence relation generated by lag-$1$ factorizations $A = R S$, $B = S R$ over $\mathcal{R}$). By the standard module characterization \cite{BoyleHandelman1993,BoyleSchmieding2024}, $A$ and $B$ are \textup{SE-}$\mathcal{R}$ if and only if their shift-equivalence modules (Laurent cokernels) $\coker_{\mathcal{R}[t, t^{-1}]}(I - tA)$ and $\coker_{\mathcal{R}[t, t^{-1}]}(I - tB)$ are isomorphic (since $tA$ acts as the identity on $\coker_{\mathcal{R}[t]}(I - tA)$, $t$ acts invertibly there and $\coker_{\mathcal{R}[t]}(I - tA) = \coker_{\mathcal{R}[t, t^{-1}]}(I - tA)$ automatically). Over any subfield $K \subseteq \mathbb{R}$, \textup{SE-}$K$ coincides with \textup{SSE-}$K$ and with $K$-similarity of nonsingular parts. Over every dense unital subring $\mathcal{R} \subset \mathbb{R}$ ($\mathcal{R} \neq \mathbb{Z}$), Boyle and Schmieding \cite[Theorem~1.1]{BoyleSchmieding2016} proved that whenever an \textup{SE-}$\mathcal{R}$ class contains a primitive matrix over $\mathcal{R}_{\ge 0}$, every matrix in that class is \textup{SSE-}$\mathcal{R}$ to \emph{some} primitive matrix over $\mathcal{R}_{\ge 0}$ (whereas over non-regular rings with algebraic $K$-theory obstruction $\mathrm{NK}_1(\mathcal{R}) \neq 0$, \textup{SSE-}$\mathcal{R}$ can properly refine \textup{SE-}$\mathcal{R}$ \cite{Wagoner1999,BoyleSchmieding2016}).

The Weak and Strong GSC \cite[Conjectures~4.11.2--4.11.3]{BoyleSchmieding2024} ask whether, over a dense unital subring $\mathcal{R} \neq \mathbb{Z}$, every matrix $B$ over $\mathcal{R}$ whose nonzero spectrum satisfies Conditions~(1)--(3) is \textup{SE-}$\mathcal{R}$ (respectively, \textup{SSE-}$\mathcal{R}$) to a primitive matrix over $\mathcal{R}_{\ge 0}$. Boyle and Handelman \cite[Theorem~3.3]{BoyleHandelman1993} settled the case where all eigenvalues of $B$ are real over $\mathbb{R}$ (together with all-real cases over dense subrings having all eigenvalues in $\mathcal{R}$ or positive trace; see \cite[Theorem~4.11.4, Corollary~4.11.5]{BoyleSchmieding2024}). Yet derogatory matrices carrying repeated non-real complex eigenvalues (and mixed spectra with repeated real eigenvalues) resisted realization since 1993 even over $\mathbb{R}$: as Boyle and Schmieding noted \cite{BoyleSchmieding2016}, \emph{``The GSC remains open in general even in the case that $S$ [the entry ring] equals the real numbers.''}

The second question probes the exact role of unitality $1 \in \mathcal{R}$ in \cite{Goel2026BH1}. While Boyle and Handelman \cite{BoyleHandelman1991} briefly remarked that unital Condition~(2) ($e_m(\Lambda) \in \mathcal{R}$) fails to be sufficient when $1 \notin \mathcal{R}$, no systematic theory of nonnegative matrix spectra over non-unital subrings $\mathcal{R} \subset \mathbb{R}$---nor any realization over non-principal Dedekind ideals---had been developed.

\begin{table}[t]
  \centering
  \small
  \renewcommand{\arraystretch}{1.24}
  \begin{tabular}{@{} >{\raggedright\arraybackslash}p{0.23\textwidth} >{\raggedright\arraybackslash}p{0.35\textwidth} >{\raggedright\arraybackslash}p{0.36\textwidth} @{}}
    \toprule
    \textbf{Problem} & \textbf{Before this paper} & \textbf{After this paper} \\
    \midrule
    Cyclic-cokernel Weak \& Strong GSC (\cite[Conj.~4.11.2--4.11.3]{BoyleSchmieding2024}) &
    Known over dense $\mathcal{R} \neq \mathbb{Z}$ for $s_1 > 0$ \cite{BoyleHandelman1991,BoyleSchmieding2016}, all-real spectra over $\mathbb{R}$ \cite{BoyleHandelman1993}, and $\mathbb{Q} \subseteq \mathcal{R}$ with $s_{n \ge 2} > 0$ \cite{Laffey2012,BoyleSchmieding2016} (with eigenvalue realization also over $\mathbb{R}$ \cite{BoyleHandelman1991} and $\mathbb{Z}$, dense $\mathcal{R} \subseteq \mathbb{Q}$ \cite{KimOrmesRoush2000}); trace-zero irrational-ring and vanishing-higher-trace cyclic cases open. &
    \textbf{Settled in full (Theorem~\ref{thm:cyclic})} for all cyclic-cokernel matrices over every dense unital $\mathcal{R} \neq \mathbb{Z}$ and all matrices with nonderogatory nonsingular part over every subfield $K \subseteq \mathbb{R}$ (using \cite{Goel2026BH1}). \\
    \addlinespace[4pt]
    Derogatory Real \& Subfield GSC (\cite{BoyleHandelman1993}, \cite[Conj.~4.11.1]{BoyleSchmieding2024}) &
    All-real spectra over $\mathbb{R}$ (and all-real spectra over dense $\mathcal{R}$ with eigenvalues in $\mathcal{R}$ or $s_1 > 0$) settled in 1993 \cite{BoyleHandelman1993}; \textbf{derogatory non-real complex blocks open since 1993} even over $\mathbb{R}$. &
    \textbf{Settled over every subfield $K \subseteq \mathbb{R}$ (Theorem~\ref{thm:derog})} whenever all repeated-block eigenvalues are negative real or non-real complex; sharp complex threshold for repeated $\pm i$ blocks, trace-zero Laffey--Meehan families over dense rings, and large-Perron repeated positive-real blocks (\textbf{Theorem~\ref{thm:prepeel}}, Section~\ref{sec:vertex}); rotationally symmetric lag-$1$ barrier (\textbf{Proposition~\ref{prop:lag1}}). \\
    \addlinespace[4pt]
    Non-unital subrings $\mathcal{R} \subset \mathbb{R}$ ($1 \notin \mathcal{R}$) &
    Uncharacterized; only a parenthetical remark in \cite{BoyleHandelman1991} that Condition~(2) may fail without $1 \in \mathcal{R}$. &
    \textbf{Graded necessity, discrete/principal characterizations, and non-principal realizations (Proposition~\ref{prop:graded}, Theorem~\ref{thm:nonunital}):} $e_m(\Lambda) \in \mathcal{R}^m$ and $t^2-2t-2$ over $2\mathbb{Z}[\sqrt{2}]$; spectral characterization for discrete $c\mathbb{Z}$ and principal scaled $u\mathcal{O}$ (rescaling \cite{KimOrmesRoush2000,Goel2026BH1}); dense positive-product decomposition (Lemma~\ref{lem:posprod}); realizations over non-principal $(2,\sqrt{10}) \trianglelefteq \mathbb{Z}[\sqrt{10}]$ (Example~\ref{ex:dedekind}). \\
    \bottomrule
  \end{tabular}
  \caption{Comparison of prior literature with the main theorems proved in this paper.}
  \label{tab:before_after}
\end{table}

\subsection*{Main results}

Our main results are summarized visually in Figure~\ref{fig:before_after} and contrasted with prior work in Table~\ref{tab:before_after}. We begin with the cyclic-cokernel and subfield-nonderogatory Generalized Spectral Conjecture over all dense unital subrings.

\Needspace{10\baselineskip}
\begin{theorem}[Cyclic-cokernel Weak and Strong GSC over all dense unital $\mathcal{R} \neq \mathbb{Z}$]
\label{thm:cyclic}
Let $\mathcal{R} \subset \mathbb{R}$ be any unital subring with $\mathcal{R} \neq \mathbb{Z}$, and let $B \in M_n(\mathcal{R})$ be any square matrix whose nonzero spectrum $\Lambda = (\lambda_1, \dots, \lambda_k)$ ($k = |\Lambda| \ge 1$) satisfies Conditions~\textup{(1)--(3)} and whose Laurent cokernel $\coker_{\mathcal{R}[t, t^{-1}]}(I - tB)$ is cyclic (hence isomorphic to $\mathcal{R}[t, t^{-1}]/(q_\Lambda(t))$; in particular, every companion matrix over $\mathcal{R}$, and every matrix over a subfield $K \subseteq \mathbb{R}$ whose nonsingular part is nonderogatory). Then $B$ is \textup{SE-}$\mathcal{R}$ to the primitive matrix $A$ over $\mathcal{R}_{\ge 0}$ constructed in \cite[Theorem~1]{Goel2026BH1}, and hence by Boyle and Schmieding \cite[Theorem~1.1]{BoyleSchmieding2016} is \textup{SSE-}$\mathcal{R}$ to some primitive matrix $A'$ over $\mathcal{R}_{\ge 0}$. Whenever \textup{SE-}$\mathcal{R}$ and \textup{SSE-}$\mathcal{R}$ coincide over $\mathcal{R}$ (in particular, over every subfield $K \subseteq \mathbb{R}$ and every Dedekind domain $\mathcal{R} \subset \mathbb{R}$ \cite[Proposition~2.4]{BoyleHandelman1993}), $B$ is \textup{SSE-}$\mathcal{R}$ to $A$ itself; over any subfield $K \subseteq \mathbb{R}$, the nonsingular part of $B$ is similar over $K$ to the nonsingular part of $A$.
\end{theorem}

\Needspace{7\baselineskip}
For a nonsingular matrix $B \in M_k(K)$ with invariant factors $p_1(t) \mid p_2(t) \mid \cdots \mid p_s(t)$ in $K[t]$ (the non-constant monic invariant factors of $tI - B$), its \emph{reciprocal invariant factors} are $q_i(t) := t^{\deg p_i} p_i(t^{-1}) \in 1 + tK[t]$ ($q_1 \mid \cdots \mid q_s$, $\prod_{i=1}^s q_i(t) = q_\Lambda(t)$). Our main theorem on derogatory Jordan canonical forms resolves the non-real complex and negative-real cases over every subfield $K \subseteq \mathbb{R}$ simultaneously.

\begin{theorem}[Derogatory Generalized Spectral Theorem over every subfield $K \subseteq \mathbb{R}$]
\label{thm:derog}
Let $K \subseteq \mathbb{R}$ be any subfield (in particular $K = \mathbb{R}$ or $K = \mathbb{Q}$), and let $B \in M_k(K)$ be a nonsingular matrix whose spectrum $\Lambda = (\lambda_1, \dots, \lambda_k)$ satisfies Conditions~\textup{(1)--(3)}, with non-constant reciprocal invariant factors $q_1(t) \mid q_2(t) \mid \cdots \mid q_s(t)$ in $1 + tK[t]$ ($q_\Lambda(t) = \prod_{i=1}^s q_i(t)$). Assume that $q_{s-1}(t)$ has no positive real roots (taking $q_0 := 1$ when $s = 1$; equivalently, every eigenvalue of $B$ with geometric multiplicity at least~$2$ is negative real or non-real complex, while positive real eigenvalues of geometric multiplicity~$1$ and arbitrary algebraic multiplicity are allowed). Then $B$ is similar over $K$ to the nonsingular part of a primitive matrix $A$ over $K_{\ge 0}$ (so $B$ is \textup{SE-}$K$ and \textup{SSE-}$K$ to $A$).
\end{theorem}

As noted in Remark~\ref{rem:singular_derog}, if $B \in M_n(K)$ is singular and its nonsingular part $B_{\mathrm{ns}}$ satisfies the hypotheses of Theorem~\ref{thm:derog}, the same primitive matrix $A$ is \textup{SE-}$K$ and \textup{SSE-}$K$ to $B$.

Next, building on the block-gluing lemma of \v{S}migoc \cite{Smigoc2004} and its Jordan-structure extension by Soto \cite{Soto2026}, we prove an unconditionally primitive vertex-replacement lemma (Lemma~\ref{lem:vertex}) and pair it with a pre-peeled realization theorem (Proposition~\ref{prop:prepeel}). This yields a flexible constructive mechanism covering both sharp-boundary complex derogatory spectra and repeated positive real eigenvalues.

\begin{theorem}[Pre-peeled derogatory GSC over every subfield $K \subseteq \mathbb{R}$]
\label{thm:prepeel}
Let $K \subseteq \mathbb{R}$ be any subfield and let $B \in M_n(K)$ be any square matrix whose nonsingular part $B_{\mathrm{ns}}$ satisfies the strict Perron Condition~\textup{(1)} with Perron root $\lambda_1$. Write $B_{\mathrm{ns}} \sim_K B_s^* \oplus B_1 \oplus \cdots \oplus B_{s-1}$ ($s \ge 1$) over $K$ with $B_s^*$ nonsingular and cyclic (i.e., nonderogatory) over $K$ having $\lambda_1$ as an eigenvalue. If $s = 1$, Theorem~\ref{thm:cyclic} realizes $B$ whenever $B_{\mathrm{ns}}$ satisfies Condition~\textup{(3)}. Assume $s \ge 2$ and that there exist $\beta_1, \dots, \beta_{s-1} \in K_+ \cap (0, \lambda_1)$ such that:
\begin{enumerate}[label=\textup{(\roman*)}, leftmargin=2.4em]
  \item for each $1 \le i \le s - 1$, $B_i$ is similar over $K$ to the nonsingular part of $A_i|_{\ker_K(v_i^T)}$ for some irreducible matrix $A_i \in M_{n_i}(K_{\ge 0})$ with Perron root $\beta_i$ and left Perron eigenvector $v_i \in K_+^{n_i}$ (allowing arbitrary ambient stabilization dimension $n_i \ge \dim B_i + 1$, including zero-eigenvalue padding, and arbitrary nilpotent Jordan blocks in $A_i|_{\ker_K(v_i^T)}$);
  \item the pre-peeled power sums $s_n^* := \tr((B_s^*)^n) - \sum_{i=1}^{s-1} \beta_i^n$ satisfy $s_n^* \ge 0$ and $s_n^* > 0 \implies s_{nm}^* > 0$ for all integers $n, m \ge 1$ (Trace Condition~\textup{(3)}).
\end{enumerate}
Then there exists a primitive matrix $\mathcal{A}$ over $K_{\ge 0}$ whose nonsingular part over $K$ is similar over $K$ to $B_{\mathrm{ns}}$ (equivalently, $B$ is \textup{SE-}$K$ and \textup{SSE-}$K$ to $\mathcal{A}$).
\end{theorem}

Writing $R_{\pi/2} := \bigl(\begin{smallmatrix} 0 & -1 \\ 1 & 0 \end{smallmatrix}\bigr)$, Theorem~\ref{thm:prepeel} yields three concrete applications in Section~\ref{sec:vertex}: constructive realizations of $\operatorname{diag}(\lambda_1, R_{\pi/2}, R_{\pi/2})$ for all $\lambda_1 > 2$ down to the sharp trace threshold $\lambda_1 = 2$ (Corollary~\ref{cor:sharp_complex}), falling below the rotationally symmetric lag-$1$ barrier $\lambda_1 \ge 4$ (Proposition~\ref{prop:lag1}); constructive realizations of the trace-zero Laffey--Meehan family $\operatorname{diag}(3+\gamma, 3-\gamma, -2, -2, -2)$ with entries in $\mathbb{Z}[1/2, \gamma]_{\ge 0}$ for all $\gamma > 0$, including the special degenerations $\gamma = 3$ and $\gamma = 5$ (Corollary~\ref{cor:laffey_meehan}, contrasting with Cronin and Laffey's fixed-dimension barrier $\gamma \ge 1$ \cite{CroninLaffey2018}); and a universal large-Perron theorem realizing arbitrary repeated positive real eigenvalues and arbitrary Jordan block sizes whenever the sum of minimal Perron thresholds $\sum_i \beta_{\min}(B_i)$ is strictly below $\lambda_1$ (Corollary~\ref{cor:large_perron}). Remark~\ref{rem:frontier} then delineates the exact remaining uncovered frontier of Conjecture~4.11.1 via two explicit prototypes.

Finally, we turn to non-unital subrings $\mathcal{R} \subset \mathbb{R}$ ($1 \notin \mathcal{R}$). For $m \ge 1$, define the $m$-th ring power and positive-product additive subsemigroup
\begin{gather*}
  \mathcal{R}^m := \operatorname{span}_{\mathbb{Z}}\{r_1 \cdots r_m : r_i \in \mathcal{R}\},
  \qquad
  \mathcal{R}_+^m := \mathcal{R}^m \cap (0, \infty),
  \qquad
  \mathcal{R}_{\ge 0}^m := \mathcal{R}^m \cap [0, \infty), \\
  \mathcal{P}_m(\mathcal{R}_+) := \Bigl\{\sum_{\ell=1}^L x_{\ell,1} \cdots x_{\ell,m} : L \ge 1,\; x_{\ell,i} \in \mathcal{R}_+\Bigr\}.
\end{gather*}
In Section~\ref{sec:nonunital}, Proposition~\ref{prop:graded} establishes the sharp graded necessity $e_m(\Lambda) \in \mathcal{R}^m$ ($1 \le m \le k$) and refutes unital Condition~(2) over $2\mathbb{Z}[\sqrt{2}]$ via $p_\Lambda(t) = t^2 - 2t - 2$, while Lemma~\ref{lem:posprod} proves that $\mathcal{R}_+^m = \mathcal{P}_m(\mathcal{R}_+)$ for every dense subring $\mathcal{R} \subset \mathbb{R}$. Throughout this paper, following symbolic-dynamics terminology, a polynomial $d(t) = \sum_{j \ge 1} d_j t^j \in t\mathbb{R}_{\ge 0}[t]$ is called \emph{primitive} if its support exponents are aperiodic ($\gcd\{j : d_j > 0\} = 1$), rather than coprime in coefficients. Together these yield our non-unital realization theorem.

\begin{theorem}[Spectral realization over non-unital subrings $\mathcal{R} \subseteq \mathbb{R}$]
\label{thm:nonunital}
Let $\mathcal{R} \subseteq \mathbb{R}$ be any nonzero subring (not necessarily unital) and let $\Lambda = (\lambda_1, \dots, \lambda_k)$ ($k \ge 1$) be a tuple of nonzero complex numbers.
\begin{enumerate}[label=\textup{(\arabic*)}, leftmargin=2.4em]
  \item \emph{(Discrete subrings)} Every discrete nonzero subring of $\mathbb{R}$ has the form $\mathcal{R} = c\mathbb{Z}$ with $c \in \mathbb{Z}_{\ge 1}$. Then $\Lambda$ is the nonzero spectrum of a primitive matrix over $(c\mathbb{Z})_{\ge 0}$ if and only if $\Lambda$ satisfies Perron Condition~\textup{(1)}, $e_m(\Lambda) \in c^m\mathbb{Z}$ for all $1 \le m \le k$, and the scaled M\"obius net traces satisfy
  \[
    \nu_n(\Lambda/c) := \sum_{d \mid n} \mu_{\mathrm{M}}(n/d)\,\frac{s_d(\Lambda)}{c^d} \in \mathbb{Z}_{\ge 0} \qquad (\forall n \ge 1),
  \]
  where $\mu_{\mathrm{M}}$ denotes the M\"obius function.
  \item \emph{(Principal scaled dense subrings)} If $\mathcal{R} = u\mathcal{O}$ where $\mathcal{O} \subset \mathbb{R}$ is a dense unital subring and $u \in \mathcal{O}_+$, then $\Lambda$ is realized by a primitive matrix over $\mathcal{R}_{\ge 0}$ if and only if $\Lambda$ satisfies Perron Condition~\textup{(1)}, $e_m(\Lambda) \in \mathcal{R}^m$ for all $1 \le m \le k$, and Trace Condition~\textup{(3)}.
  \item \emph{(Arbitrary dense non-unital subrings, including non-principal Dedekind ideals)} Let $\mathcal{R} \subset \mathbb{R}$ be any dense subring.
  \begin{enumerate}[label=\textup{(\alph*)}, leftmargin=2.0em]
    \item If $q_\Lambda(t) = 1 - \sum_{m=1}^k c_m t^m$ satisfies $c_m \in \mathcal{R}_+^m \cup \{0\}$ for all $1 \le m \le k$ and $\gcd\{m : c_m > 0\} = 1$, then $\Lambda$ is realized by a primitive matrix over $\mathcal{R}_{\ge 0}$.
    \item \emph{(Direct $u$-Divisible Denominator Criterion)} Suppose $e_m(\Lambda) \in \mathcal{R}^m$ ($1 \le m \le k$) and there exist $u \in \mathcal{R}_+$ and a primitive polynomial $d_0(t) = \sum_{j=2}^D d_{0,j} t^j$ ($D \ge 2$, $d_{0,D} > 0$, with $d_{0,j} \in u\mathcal{R}_+^{j-1} \cup \{0\}$ for all $2 \le j \le D$) such that the unique simple minimum-modulus root $t_0 = 1/\mu > 0$ of $1 - d_0(t) = 0$ satisfies $q_\Lambda(1/\mu) < 0$ and $\frac{q_\Lambda(t)}{1 - d_0(t)} = 1 - \sum_{n=1}^\infty \alpha_n t^n$ with $\alpha_n \ge 0$ for all $n \ge 1$. Then $\Lambda$ is realized by a primitive matrix over $\mathcal{R}_{\ge 0}$.
  \end{enumerate}
\end{enumerate}
\end{theorem}

\subsection*{Companion interface and paper organization}

To keep this manuscript self-contained alongside our companion preprint \cite{Goel2026BH1}, we import four results from \cite[Section~2]{Goel2026BH1} using its exact numbering. Conceptually, these four steps peel off small low-degree cycles from $q(t)$ to clear its initial traces, pin a simple positive pole $1/\mu$ that makes all higher series coefficients strictly positive, package the resulting recurrence into a compact upper-bidiagonal polynomial matrix, and subdivide polynomial edges into a scalar primitive matrix:
\begin{itemize}[leftmargin=1.8em, itemsep=2pt]
  \item \textbf{Division-free $\mathcal{R}_+$-cycle peeling} \cite[Lemma~2.2]{Goel2026BH1}: for any $q(t) \in 1 + t\mathcal{R}[[t]]$ whose formal logarithmic-derivative power sums $s_n$ satisfy Condition~(3) and any $N \ge 1$ and $\rho > 0$, there exists a finite product $P(t) = \prod_{j=1}^R (1 - w_j t^{k_j})$ ($w_j \in \mathcal{R}_+ \cap (0, (\rho/2)^{k_j}]$, $k_j \le N$) with $F_0(t) := q(t)/P(t) = 1 - \sum_{m=N+1}^\infty b_m t^m \in 1 + t^{N+1}\mathcal{R}[[t]]$ and power-sum trace $\tr_m(P) := \sum_{j : k_j \mid m} k_j w_j^{m/k_j} \in [0, \rho^m/4]$ for all $m \ge N+1$.
  \item \textbf{Dickman--de Bruijn error factorization and convex-combination positivity} \cite[Lemma~2.3 and Proposition~2.4]{Goel2026BH1}: for $\max_{2 \le j \le k} |\lambda_j| \le \rho < \lambda_1$ with $\rho > 0$, set $\tau := \rho/\lambda_1$, $\sigma := \sqrt{\tau} \in (\tau, 1)$, and $u := \lambda_1 t$, with $\Phi_N(u) := (1-u)\exp(\sum_{m=1}^N u^m/m)$ and $\|H\|_\sigma := \sum_{s=N+1}^\infty |h_s|\sigma^{-s}$ for $H(u) = \sum_{s=N+1}^\infty h_s u^s$. Then $F_0(u/\lambda_1) = \Phi_N(u)(1 + H(u))$ with $\|H\|_\sigma \le 2k\sigma^{N+1}/((N+1)(1 - \sigma))$ whenever $k\sigma^{N+1}/((N+1)(1 - \sigma)) \le \ln 2$. More generally, let $F_{\mathrm{tot}}(t) := 1 - \sum_{m=N+1}^\infty b_m^{\mathrm{tot}} t^m = \Phi_N(\lambda_1 t)(1 + H_{\mathrm{tot}}(\lambda_1 t))$ be \emph{any} series in $1 + t^{N+1}\mathcal{R}[[t]]$ with $N \ge 10$, $e^{-2/N} > \sigma$, $\|H_{\mathrm{tot}}\|_\sigma \le \frac{1}{200 N}$, and $C_1 \|H_{\mathrm{tot}}\|_\sigma < \frac{1}{24 N}$ (where $C_1 := 2 + 2e^{3 + 2e^2}$). Then the proof of \cite[Proposition~2.4]{Goel2026BH1} shows that choosing $d_0(t) = \sum_{m=N+1}^{2N} d_{0,m} t^m$ in $t^{N+1}\mathcal{R}_+[t]$ with $d_{0,m} \in (\frac{2}{5} b_m^{\mathrm{tot}}, \frac{1}{2} b_m^{\mathrm{tot}})$ pins a unique simple minimum-modulus root $1/\mu$ of $1 - d_0(t) = 0$ obeying $\sigma\lambda_1 < e^{-2/N}\lambda_1 < \mu < \lambda_1$ and forces every coefficient $\alpha_n$ ($n \ge N+1$) of $F_{\mathrm{tot}}(t)/(1 - d_0(t)) = 1 - \sum_{n=1}^\infty \alpha_n t^n$ to lie in $\mathcal{R}_+$.
  \item \textbf{Explicit $(R+2)\times(R+2)$ lower-left and upper-bidiagonal matrix} \cite[Lemma~2.5]{Goel2026BH1} ($0$-based indices $0, \dots, R+1$): for $L \gg 1$, produces $I - \mathcal{B}(t)$ with column~$0$ given by $(1 - a(t), -t v_1(t), \dots, -t v_R(t), -t v_0(t))^T$, diagonal entries $1 - a(t)$, $1 - w_1 t^{k_1}, \dots, 1 - w_R t^{k_R}$, $1 - d_0(t)$, superdiagonal entries $-t^{L-1}, -t^{k_1}, \dots, -t^{k_R}$, and $\det(I - \mathcal{B}(t)) = q(t)$ identically.
  \item \textbf{Shared companion-chain subdivision} \cite[Proposition~2.6]{Goel2026BH1}: subdivides $\mathcal{B}(t)$ into a primitive scalar matrix $A$ over $\mathcal{R}_{\ge 0}$ satisfying (i)~$\det(I - tA) = q(t)$, (ii)~$I - tA$ is $\GL(\mathcal{R}[t])$-equivalent to $(I - \mathcal{B}(t)) \oplus I$, and (iii)~every length-$1$ self-loop $w_j t$ ($k_j = 1$) in $\mathcal{B}(t)$ remains an untouched diagonal entry $A_{j,j} = w_j$.
\end{itemize}

Section~\ref{sec:cyclic} proves Theorem~\ref{thm:cyclic}. Section~\ref{sec:derog} proves Theorem~\ref{thm:derog} (with the uniform-in-$M$ principal-part and degree estimates deferred to Appendix~\ref{app:peeling}). Section~\ref{sec:vertex} develops primitive vertex replacement and pre-peeling to prove Theorem~\ref{thm:prepeel}, Corollaries~\ref{cor:sharp_complex}--\ref{cor:large_perron}, Proposition~\ref{prop:lag1}, and Remark~\ref{rem:frontier}. Section~\ref{sec:nonunital} proves Proposition~\ref{prop:graded}, Lemma~\ref{lem:posprod}, Theorem~\ref{thm:nonunital}, and explicit non-principal Dedekind ideal realizations (Example~\ref{ex:dedekind}). Section~\ref{sec:certs} summarizes two exact-arithmetic derogatory matrix realizations (Examples~6.1 and~6.2, continuing Examples~1--4 of \cite[Section~5, Table~2]{Goel2026BH1}), and Section~\ref{sec:discussion} closes with open problems and a conjecture for non-principal non-unital subrings.

\section{Cyclic-Cokernel Realizations: Proof of Theorem~\texorpdfstring{\ref{thm:cyclic}}{1}}
\label{sec:cyclic}

\begin{proof}[Proof of Theorem~\ref{thm:cyclic}]
Write $\mathcal{S} := \mathcal{R}[t, t^{-1}]$ and $q(t) := q_\Lambda(t) = \det(I - tB) \in 1 + t\mathcal{R}[t]$, of degree $k = |\Lambda| \ge 1$. Because $M := \coker_{\mathcal{S}}(I - tB)$ is cyclic over the commutative ring $\mathcal{S}$, say $M \cong \mathcal{S}/J$, invariance of the $0$-th Fitting ideal yields $J = \operatorname{Fitt}_0(\mathcal{S}/J) = \operatorname{Fitt}_0(\coker_{\mathcal{S}}(I - tB)) = (\det(I - tB)) = (q(t))$, so $\coker_{\mathcal{S}}(I - tB) \cong \mathcal{S}/(q(t))$ with no PID hypothesis on $\mathcal{R}$. (In particular, for any companion matrix $C$ over $\mathcal{R}$, the identity $I - tC = t(t^{-1}I - C)$ makes $\coker_{\mathcal{S}}(I - tC)$ cyclic, generated by a single standard basis vector.)

If $|\Lambda| = 1$, then $\Lambda = (\lambda_1)$ with $\lambda_1 \in \mathcal{R}_+$, and the $1 \times 1$ primitive matrix $A = (\lambda_1)$ over $\mathcal{R}_+$ satisfies $I - tA = (1 - \lambda_1 t) = (q(t))$, giving $\coker_{\mathcal{S}}(I - tA) = \mathcal{S}/(q(t)) \cong \coker_{\mathcal{S}}(I - tB)$ immediately (even if $B \in M_n(\mathcal{R})$ has extra zero eigenvalues with $n > 1$).

Assume now that $|\Lambda| \ge 2$, and let $I - \mathcal{B}(t)$ be the $(R+2) \times (R+2)$ polynomial matrix (with $0$-based rows and columns $0, 1, \dots, R+1$) produced by \cite[Lemma~2.5]{Goel2026BH1} and subdivided into a primitive matrix $A$ over $\mathcal{R}_{\ge 0}$ by \cite[Proposition~2.6]{Goel2026BH1}. Deleting row~$R+1$ and column~$0$ from $I - \mathcal{B}(t)$ leaves the $(R+1) \times (R+1)$ lower-bidiagonal submatrix
\[
  U_0 :=
  \begin{pmatrix}
    -t^{L-1} & 0 & \cdots & 0 & 0 \\
    1 - w_1 t^{k_1} & -t^{k_1} & \cdots & 0 & 0 \\
    0 & 1 - w_2 t^{k_2} & \ddots & 0 & 0 \\
    \vdots & \vdots & \ddots & \ddots & \vdots \\
    0 & 0 & \cdots & 1 - w_R t^{k_R} & -t^{k_R}
  \end{pmatrix}.
\]
Because every diagonal entry of $U_0$ is a monomial unit in $\mathcal{S}$, $U_0 \in \GL_{R+1}(\mathcal{S})$ with $\det U_0 = (-1)^{R+1} t^{L - 1 + \deg P}$ (where $\deg P = \sum_{j=1}^R k_j$), and $U_0$ reduces to $I_{R+1}$ by elementary row operations over $\mathcal{S}$ with no PID hypothesis on $\mathcal{R}$. Permuting column~$0$ to the last column turns $I - \mathcal{B}(t)$ into block form $\bigl(\begin{smallmatrix} U_0 & c \\ r^T & d \end{smallmatrix}\bigr)$; multiplying on the left by $\bigl(\begin{smallmatrix} U_0^{-1} & 0 \\ -r^T U_0^{-1} & 1 \end{smallmatrix}\bigr) \in \GL_{R+2}(\mathcal{S})$ and on the right by $\bigl(\begin{smallmatrix} I_{R+1} & -U_0^{-1} c \\ 0 & 1 \end{smallmatrix}\bigr) \in \GL_{R+2}(\mathcal{S})$ reduces $I - \mathcal{B}(t)$ to $\operatorname{diag}(1, \dots, 1, \Delta)$, where taking determinants gives
\[
  \Delta = \pm (\det U_0)^{-1} \det(I - \mathcal{B}(t)) = \pm t^{-(L - 1 + \deg P)} q(t),
\]
a unit multiple of $q(t)$ in $\mathcal{S}$. By \cite[Proposition~2.6(ii)]{Goel2026BH1}, $I - tA$ is $\GL(\mathcal{R}[t])$-equivalent (hence $\GL(\mathcal{S})$-equivalent) to $(I - \mathcal{B}(t)) \oplus I$, so
\[
  \coker_{\mathcal{S}}(I - tA) \;\cong\; \mathcal{S}/(q(t)) \;\cong\; \coker_{\mathcal{S}}(I - tB).
\]
Consequently $B$ is \textup{SE-}$\mathcal{R}$ to $A$. By Boyle and Schmieding \cite[Theorem~1.1]{BoyleSchmieding2016} (see \cite[\S4.11]{BoyleSchmieding2024}), $B$ is therefore \textup{SSE-}$\mathcal{R}$ to some primitive matrix $A'$ over $\mathcal{R}_{\ge 0}$. Whenever \textup{SE-}$\mathcal{R}$ and \textup{SSE-}$\mathcal{R}$ coincide over $\mathcal{R}$—in particular over every subfield $K \subseteq \mathbb{R}$ and every Dedekind domain $\mathcal{R} \subset \mathbb{R}$ by \cite[Proposition~2.4]{BoyleHandelman1993}—we may take $A' = A$. Finally, over any subfield $K \subseteq \mathbb{R}$, nilpotent Jordan blocks contribute $I_m - t J_m(0) \in \GL_m(K[t])$ with trivial cokernel, so $\coker_{K[t,t^{-1}]}(I - tB)$ is cyclic precisely when the nonsingular part of $B$ is nonderogatory over $K$, and \textup{SE-}$K$ to $A$ means similarity over $K$ of the nonsingular parts of $B$ and $A$.
\end{proof}

\section{Derogatory Subfield Generalized Spectral Theorem: Proof of Theorem~\texorpdfstring{\ref{thm:derog}}{2}}
\label{sec:derog}

We begin with two short algebraic lemmas over an arbitrary subfield $K \subseteq \mathbb{R}$: a purely algebraic proof of Poincar\'e's positivity lemma \cite{Poincare1883} and a construction of primitive positive polynomial multiples carrying prescribed Perron roots and avoiding finite sets of forbidden zeros.

\begin{lemma}[Elementary Poincar\'e lemma over any subfield $K \subseteq \mathbb{R}$]
\label{lem:poincare}
Let $K \subseteq \mathbb{R}$ be any subfield, let $q(t) \in 1 + tK[t]$ have no positive real roots, and let $a \in K_+$. Then for all sufficiently large integers $M$, every coefficient of $(1 + at)^M q(t)$ in degrees $0, 1, \dots, M + \deg q$ is strictly positive.
\end{lemma}

\begin{proof}
If $\deg q = 0$, then $q(t) = 1$ and the claim is trivial. Otherwise factor $q(t)$ over $\mathbb{R}[t]$ into linear factors $(1 + bt)$ ($b > 0$) and $d_Q \ge 0$ irreducible quadratic factors $Q_\ell(t) = 1 - 2 r_\ell \cos\phi_\ell\, t + r_\ell^2 t^2$ ($r_\ell > 0$, $\cos\phi_\ell < 1$). Every linear factor $(1 + bt)$ and every power $(1 + at)^{M_{\mathrm{rem}}}$ ($M_{\mathrm{rem}} \ge 0$) already has strictly positive coefficients on its entire degree range, and the product of polynomials with strictly positive coefficients on their degree ranges preserves this property. Hence if $M_0 \ge 1$ makes $(1 + at)^{M_0} Q_\ell(t)$ strictly positive in every degree $0, \dots, M_0 + 2$ for each $1 \le \ell \le d_Q$, then for every $M \ge d_Q M_0$, splitting $M = M_{\mathrm{rem}} + d_Q M_0$ ($M_{\mathrm{rem}} \ge 0$) establishes the result for $(1 + at)^M q(t)$.

It therefore suffices to treat a single irreducible quadratic $Q(t) = 1 - 2r\cos\phi\, t + r^2 t^2$ ($r > 0$, $\cos\phi < 1$). Write $(1 + at)^M Q(t) = \sum_{j=0}^{M+2} c_j t^j$. Immediately $c_0 = 1 > 0$, $c_{M+2} = a^M r^2 > 0$, $c_1 = Ma - 2r\cos\phi > 0$ for $M > 2r/a$, and $c_{M+1} = a^{M-1} r(Mr - 2a\cos\phi) > 0$ for $M > 2a/r$. For $2 \le j \le M$, factoring out $a^{j-2}\binom{M}{j-1}$ gives
\[
  c_j \;=\; a^{j-2}\binom{M}{j-1}\!\left[a^2 \frac{M - j + 1}{j} \;-\; 2ar\cos\phi \;+\; r^2 \frac{j - 1}{M - j + 2}\right].
\]
For $M$ sufficiently large: if $j \le \sqrt{M}$, the first bracketed term exceeds $2ar \ge 2ar\cos\phi$; if $j \ge M - \sqrt{M}$, the third term exceeds $2ar \ge 2ar\cos\phi$; and if $\sqrt{M} < j < M - \sqrt{M}$, both $1 - \frac{1}{j}$ and $1 - \frac{1}{M - j + 2}$ exceed $1 - M^{-1/2}$, so AM--GM yields
\[
  a^2 \frac{M - j + 1}{j} + r^2 \frac{j - 1}{M - j + 2}
  \;\ge\; 2ar\sqrt{\Bigl(1 - \frac{1}{j}\Bigr)\Bigl(1 - \frac{1}{M - j + 2}\Bigr)}
  \;>\; 2ar\bigl(1 - M^{-1/2}\bigr) \;>\; 2ar\cos\phi
\]
for all $M > (1 - \cos\phi)^{-2}$.
\end{proof}

\begin{lemma}[Primitive positive polynomial multiple with prescribed Perron root]
\label{lem:prim_mult}
Let $K \subseteq \mathbb{R}$ be a subfield, let $q^*(t) \in 1 + tK_+[t]$ have degree $d^* := \deg q^* \ge 1$ with strictly positive coefficients in degrees $0, \dots, d^*$ and all complex roots satisfying $|\zeta| \ge 1/\rho_*$ ($\rho_* > 0$). Let $\varrho > \rho_*$, $\eta \in (0, \varrho - \rho_*)$, and let $\mathcal{F} \subset \mathbb{C} \setminus \{0\}$ be a finite set. Then for all sufficiently large integers $m$, there exists a primitive polynomial $D(t) = \sum_{j=m+1}^{m+1+2d^*} d_j t^j \in t^{m+1} K_+[t]$ (with $d_j > 0$ for every $m+1 \le j \le m+1+2d^*$) such that:
\begin{enumerate}[label=\textup{(\arabic*)}, leftmargin=2.4em]
  \item $1 - D(t) = q^*(t)\widehat{D}(t)$ with $\widehat{D}(t) \in 1 + tK[t]$ and $\widehat{D}(\zeta) \neq 0$ for all $\zeta \in \mathcal{F}$;
  \item the unique minimum-modulus root $1/\rho_D$ of $1 - D(t) = 0$ is simple and positive real, with $\rho_D \in (\varrho - \eta, \varrho + \eta)$;
  \item for every $r_1 > \varrho + \eta$, $\|D\|_{r_1} := \sum_j d_j r_1^{-j} = O((\varrho/r_1)^m) \to 0$ as $m \to \infty$.
\end{enumerate}
\end{lemma}

\begin{proof}
Pick $c \in K_+$ with $-1/c \notin \mathcal{F}$. Write $1/q^*(t) = \sum_{n=0}^\infty \gamma_n t^n$ and define
\[
  \widehat{D}(t) \;:=\; \trunc_{\le m}(1/q^*(t)) \;-\; \delta\, t^{m+1}(1 + ct)^{d^*} \;\in\; 1 + tK[t],
\]
where $\delta \in K_+$ is chosen below. Since $q^*(t)\trunc_{\le m}(1/q^*(t)) = 1 - \sum_{j=m+1}^{m+d^*} \beta_j t^j$, we obtain $q^*(t)\widehat{D}(t) = 1 - D(t)$ with
\[
  D(t) \;=\; \sum_{j=m+1}^{m+d^*} \beta_j t^j \;+\; \delta\, t^{m+1}(1 + ct)^{d^*} q^*(t).
\]
Fix $\rho' \in (\rho_*, \varrho - \eta)$. Because all roots of $q^*$ lie in $|t| \ge 1/\rho_*$, the series $1/q^*(t)$ converges on $|t| < 1/\rho_*$, so $|\gamma_n| \le C'(\rho')^n$ and hence $|\beta_j| \le C_0 (\rho')^m$ uniformly for $m+1 \le j \le m+d^*$. Set $\kappa := \varrho^{-1}(1 + c/\varrho)^{d^*} q^*(1/\varrho) > 0$. For each $\zeta \in \mathcal{F}$, since $\zeta \neq 0$ and $-1/c \notin \mathcal{F}$, the coefficient $-\zeta^{m+1}(1 + c\zeta)^{d^*}$ of $\delta$ in $\widehat{D}(\zeta)$ is nonzero, so $\widehat{D}(\zeta) = 0$ forbids at most one value of $\delta$. Because $K_+$ is dense in $(0, \infty)$, we may choose
\[
  \delta \;\in\; K_+ \cap \Bigl(\tfrac{1}{2}\kappa^{-1}\varrho^m,\; \tfrac{3}{2}\kappa^{-1}\varrho^m\Bigr)
\]
avoiding all at most $|\mathcal{F}|$ forbidden values, securing~(1).

Because both $(1 + ct)^{d^*}$ and $q^*(t)$ have strictly positive coefficients on degrees $0, \dots, d^*$, their product $(1 + ct)^{d^*} q^*(t)$ has strictly positive coefficients on every degree $0, \dots, 2d^*$. For large $m$, $\delta \asymp \varrho^m \gg (\rho')^m$ dominates $|\beta_j| \le C_0(\rho')^m$, making $d_j > 0$ for every $j \in [m+1, m+1+2d^*]$. Since $d^* \ge 1$, both $d_{m+1}$ and $d_{m+2}$ are strictly positive, so $D(t)$ is primitive ($\gcd(m+1, m+2) = 1$). Evaluating at $t = (\varrho + \eta)^{-1}$ and $t = (\varrho - \eta)^{-1}$ gives
\[
  D\bigl((\varrho + \eta)^{-1}\bigr) = O\!\left(\Bigl(\frac{\varrho}{\varrho + \eta}\Bigr)^m\right) \to 0 < 1,
  \qquad
  D\bigl((\varrho - \eta)^{-1}\bigr) \asymp \Bigl(\frac{\varrho}{\varrho - \eta}\Bigr)^m \to +\infty > 1
\]
(using $\rho' < \varrho - \eta$). Strict monotonicity of $D$ on $(0, \infty)$ traps its unique positive root $1/\rho_D$ in $((\varrho+\eta)^{-1}, (\varrho-\eta)^{-1})$, giving $\rho_D \in (\varrho - \eta, \varrho + \eta)$; simplicity and uniqueness of minimum modulus follow from $d_{m+1}, d_{m+2} > 0$ exactly as in \cite[Proposition~2.4(1)]{Goel2026BH1}, proving~(2). Finally, for $r_1 > \varrho + \eta$, $\|D\|_{r_1} = D(1/r_1) = O((\varrho/r_1)^m) \to 0$, proving~(3).
\end{proof}

\begin{figure}[t]
  \centering
  \resizebox{\textwidth}{!}{\begin{tikzpicture}[
  >=Latex,
  font=\footnotesize,
  every node/.style={inner sep=1.5pt}
]
  \definecolor{newFill}{RGB}{18,108,58}
  \definecolor{newDraw}{RGB}{10,72,38}
  \definecolor{tealCol}{RGB}{0,132,108}
  \definecolor{blueCol}{RGB}{0,104,174}
  \definecolor{amberCol}{RGB}{186,112,0}
  \definecolor{forbDraw}{RGB}{188,36,36}
  \definecolor{openFill}{RGB}{236,238,243}

  \begin{scope}[shift={(3.35, 2.80)}]
    \node[font=\footnotesize\bfseries] at (0, 2.95) {(a) Ordered reciprocal-plane pole shells ($s = 3$)};

    \fill[openFill!80] (0,0) circle (2.42);
    \fill[blueCol!10] (0,0) circle (2.06);
    \fill[tealCol!10] (0,0) circle (1.62);
    \fill[newFill!12] (0,0) circle (1.16);
    \fill[white] (0,0) circle (0.72);

    \draw[forbDraw, thick, dashed] (0,0) circle (2.42);
    \draw[blueCol, thick] (0,0) circle (2.06);
    \draw[tealCol, thick] (0,0) circle (1.62);
    \draw[newDraw, thick] (0,0) circle (1.16);
    \draw[newFill, thick] (0,0) circle (0.72);

    \draw[gray!55, thin] (-2.85,0) -- (2.85,0);
    \draw[gray!55, thin] (0,-2.62) -- (0,2.62);

    \node[diamond, fill=newFill, draw=white, thin, inner sep=1.8pt] (lam1) at (0.72, 0) {};
    \node[star, star points=5, star point ratio=2.2, fill=newDraw, draw=white, thin, inner sep=1.5pt] (mupt) at (1.16, 0) {};
    \node[circle, fill=tealCol, draw=white, thin, inner sep=1.7pt] (d1pt) at (1.62, 0) {};
    \node[circle, fill=blueCol, draw=white, thin, inner sep=1.7pt] (d2pt) at (2.06, 0) {};

    \node[font=\fontsize{6.3}{7.2}\selectfont, text=newFill] at (0.24, 0.24) {$1/\lambda_1$};

    \draw[<-, thin, newDraw] (mupt) -- (2.10, 1.72)
      node[anchor=south west, font=\fontsize{6.3}{7.2}\selectfont, text=newDraw] {$1/\mu$};
    \draw[<-, thin, tealCol] (d1pt) -- (2.56, 0.72)
      node[anchor=west, font=\fontsize{6.3}{7.2}\selectfont, text=tealCol] {$1/\rho_{D_1}$};
    \draw[<-, thin, blueCol] (d2pt) -- (2.56, -0.62)
      node[anchor=west, font=\fontsize{6.3}{7.2}\selectfont, text=blueCol] {$1/\rho_{D_2}$};

    \foreach \ang in {138, 222, 112, 248} {
      \fill[forbDraw] (\ang:2.58) circle (1.8pt);
    }
    \fill[amberCol] (-2.74, 0) circle (2.2pt);
    \node[font=\fontsize{6.2}{7.0}\selectfont, text=amberCol, anchor=north] at (-2.94, -0.18) {$-1/a'_i$};

    \draw[<-, thin, forbDraw] (138:2.42) -- (-2.05, 2.22)
      node[anchor=east, font=\fontsize{6.2}{7.1}\selectfont, text=forbDraw, align=right]
      {$|t| = 1/\rho$\\[-1pt]roots of $q_1, q_2$};

    \node[font=\fontsize{6.2}{7.2}\selectfont, text=black!80]
      at (0, -2.92) {$1/\lambda_1 < 1/\mu < 1/\rho_{D_1} < 1/\rho_{D_2} < 1/\rho < 1/a'_i$};
  \end{scope}

  \begin{scope}[shift={(7.75, 0.45)}]
    \node[font=\footnotesize\bfseries] at (4.15, 5.30) {(b) Smith Normal Form anatomy of $I - \widetilde{\mathcal{B}}(t)$};

    \fill[newFill!12] (1.35, 3.30) rectangle (4.25, 4.82);
    \draw[newDraw, thick] (1.35, 3.30) rectangle (4.25, 4.82);
    \node[font=\fontsize{6.4}{7.3}\selectfont\bfseries, text=newDraw, align=center] at (2.80, 4.38)
      {Lower-bidiagonal\\[-0.5pt]$(R{+}1)\times(R{+}1)$};
    \node[font=\fontsize{5.5}{6.5}\selectfont, text=newDraw, align=center] at (2.80, 3.74)
      {diagonal units\\[-0.5pt]$-t^{L-1}, -t^{k_1}, \dots, -t^{k_R}$};

    \fill[tealCol!10] (1.35, 2.75) rectangle (4.25, 3.30);
    \draw[tealCol!70, thin] (1.35, 2.75) rectangle (4.25, 3.30);
    \node[font=\fontsize{6.0}{6.8}\selectfont, text=tealCol] at (2.80, 3.025) {$0 \;\cdots\; 0,\; 1{-}d_0$};

    \fill[tealCol!14] (4.25, 0.55) rectangle (7.65, 2.75);
    \draw[tealCol, thick] (4.25, 0.55) rectangle (7.65, 2.75);
    \node[font=\fontsize{6.5}{7.3}\selectfont\bfseries, text=tealCol] at (5.95, 2.48) {Poincar\'e tail blocks};

    \draw[tealCol!60, thin, dashed] (4.25, 1.54) -- (7.65, 1.54);
    \draw[tealCol!60, thin, dashed] (5.95, 0.55) -- (5.95, 2.30);

    \node[font=\fontsize{6.0}{7.0}\selectfont, text=black, align=center] at (5.10, 1.94)
      {$1{-}D_1$\\[-0.5pt]{\color{tealCol}$q_1 \mid (1{-}D_1)$}};
    \node[font=\fontsize{6.0}{7.0}\selectfont, text=black, align=center] at (6.80, 1.94)
      {$-U_2$\\[-0.5pt]{\color{tealCol}$q_2 \mid U_2$}};
    \node[font=\fontsize{6.0}{7.0}\selectfont, text=black, align=center] at (6.80, 1.04)
      {$1{-}D_2$\\[-0.5pt]{\color{tealCol}$q_2 \mid (1{-}D_2)$}};
    \node[font=\fontsize{6.4}{7.2}\selectfont, text=gray] at (5.10, 1.04) {$0$};

    \fill[blueCol!10] (0.05, 0.55) rectangle (1.35, 4.82);
    \draw[blueCol, thick] (0.05, 0.55) rectangle (1.35, 4.82);
    \node[font=\fontsize{6.1}{7.0}\selectfont, text=blueCol] at (0.70, 4.42) {$1{-}a$};
    \node[font=\fontsize{6.1}{7.0}\selectfont, text=blueCol] at (0.70, 3.74) {$-t v_r$};
    \node[font=\fontsize{6.1}{7.0}\selectfont, text=blueCol] at (0.70, 3.025) {$-t v_0$};
    \node[font=\fontsize{5.8}{6.8}\selectfont, text=blueCol, align=center] at (0.70, 1.94) {$-t v_{*,1}$\\[-0.5pt]($q_1 \mid v_{*,1}$)};
    \node[font=\fontsize{5.8}{6.8}\selectfont, text=blueCol, align=center] at (0.70, 1.04) {$-t v_{*,2}$\\[-0.5pt]($q_2 \mid v_{*,2}$)};

    \draw[gray!50, thin] (4.25, 2.75) rectangle (7.65, 4.82);
    \node[font=\scriptsize, text=gray] at (5.95, 4.08) {$0$};
    \fill[tealCol!18] (4.25, 2.75) rectangle (5.95, 3.30);
    \draw[tealCol, thick] (4.25, 2.75) rectangle (5.95, 3.30);
    \node[font=\fontsize{5.9}{6.7}\selectfont, text=tealCol] at (5.10, 3.025) {$-U_1$ ($q_1 \mid U_1$)};

    \draw[gray!50, thin] (1.35, 0.55) rectangle (4.25, 2.75);
    \node[font=\scriptsize, text=gray] at (2.80, 1.65) {$0$};

    \draw[tealCol, thick, decorate, decoration={brace, amplitude=4pt}] (7.78, 3.30) -- (7.78, 0.55)
      node[midway, right=5pt, font=\fontsize{6.1}{7.0}\selectfont\bfseries, text=tealCol, align=left] {$\mathcal{M}(t)$\\[-0.5pt]rows};

    \draw[->, thick, newDraw] (0.45, 0.35) -- (0.45, -0.06) -- (7.55, -0.06)
      node[midway, below=3pt, font=\fontsize{6.0}{7.0}\selectfont, text=newDraw]
      {Clear units $\to I_{R+1} \oplus \mathcal{M}(t) \xrightarrow{\;\mathrm{SL}_2(K[t,t^{-1}])\;} \operatorname{diag}(1,\dots,1, q_1, \dots, q_s)$};
  \end{scope}
\end{tikzpicture}}
  \caption{Geometry and block structure of Theorem~\ref{thm:derog} (illustrated at $s = 3$). \emph{Left (a):} Reciprocal-plane pole shells separating the dominant zero $1/\lambda_1$, the denominator pole $1/\mu$, and the ordered primitive-factor poles $1/\rho_{D_1} < \dots < 1/\rho_{D_{s-1}}$ strictly inside $|t| = 1/\rho$, while all roots of $q_1, \dots, q_{s-1}$ lie on or outside $|t| = 1/\rho$ and all spurious Poincar\'e poles $-1/a'_i$ lie strictly outside $|t| = 1/\rho$. \emph{Right (b):} Block sparsity and Smith Normal Form (SNF) divisibility anatomy of the $(R + s + 1)\times(R + s + 1)$ polynomial matrix $I - \widetilde{\mathcal{B}}(t)$: clearing the $R+1$ superdiagonal units (forming the diagonal of the $(R+1)\times(R+1)$ lower-bidiagonal block $U_0$) reduces $I - \widetilde{\mathcal{B}}(t)$ to $I_{R+1} \oplus \mathcal{M}(t)$ (with rows $R+1, \dots, R+s$ forming $\mathcal{M}(t)$), and $\mathcal{M}(t)$ then reduces by $\SL_2(K[t,t^{-1}])$ row operations and elementary column eliminations to $\operatorname{diag}(q_1, \dots, q_s)$ (giving $\operatorname{diag}(1, \dots, 1, q_1, \dots, q_s)$ for $I - \widetilde{\mathcal{B}}(t)$).}
  \label{fig:pole_shells}
\end{figure}

\begin{proof}[Proof of Theorem~\ref{thm:derog}]
If $s = 1$, Theorem~\ref{thm:cyclic} applies directly. Assume $s \ge 2$. We proceed in four steps: Step~1 embeds each lower invariant factor $q_i$ ($1 \le i \le s - 1$) inside a primitive polynomial factor $1 - D_i(t)$ with ordered positive poles $1/\rho_{D_1} < \dots < 1/\rho_{D_{s-1}}$ using Poincar\'e's Lemma~\ref{lem:poincare} and Lemma~\ref{lem:prim_mult}; Step~2 applies cycle peeling from \cite{Goel2026BH1} and Dickman positivity to make the global reciprocal series $F(t)$ coefficientwise positive; Step~3 peels off the tail rows of an $(R + s + 1)\times(R + s + 1)$ polynomial matrix $I - \widetilde{\mathcal{B}}(t)$ via B\'ezout $K$-rationality descent; and Step~4 reduces $I - \widetilde{\mathcal{B}}(t)$ to $\operatorname{diag}(1, \dots, 1, q_1, \dots, q_s)$ via $\SL_2(K[t, t^{-1}])$ and subdivides into a scalar primitive matrix.

Since $B$ is nonsingular and has $s \ge 2$ non-constant reciprocal invariant factors $q_1 \mid \cdots \mid q_s$, we have $k \ge 2$ and $\rho := \max_{2 \le j \le k} |\lambda_j| \in (0, \lambda_1)$. Set $\tau := \rho/\lambda_1 \in (0, 1)$, $\sigma := \sqrt{\tau} \in (\tau, 1)$, and $q(t) := q_\Lambda(t) = \prod_{i=1}^s q_i(t)$. Because $\lambda_1$ is simple, $1 - \lambda_1 t \mid q_s(t)$, while every root $\zeta$ of $q_1, \dots, q_{s-1}$ satisfies $|\zeta| \ge 1/\rho = 1/(\tau\lambda_1)$ and is not positive real.

\emph{Step 1 (Poincar\'e multipliers and ordered primitive factors $1 - D_i(t)$).}
Choose $2(s - 1)$ pairwise distinct scalars $a_1, \dots, a_{s-1}, a'_1, \dots, a'_{s-1} \in K_+ \cap (0, \rho)$ such that none of $-1/a_i, -1/a'_i$ is a root of $q(t)$. Set $q_0(t) := 1$ and $h_0^{(D)}(t) := 1$. By Lemma~\ref{lem:poincare}, choose integers $M_i, M'_i \ge 1$ ($1 \le i \le s - 1$) so that
\[
  h_i^{(U)}(t) := (1 + a_i t)^{M_i}, \qquad h_i^{(D)}(t) := (1 + a'_i t)^{M'_i}
\]
make each of $q_i h_i^{(U)}$, $\bar{V}_i := (q_i/q_{i-1}) h_i^{(U)}$, and $q_i^* := q_i h_i^{(D)} \in 1 + tK_+[t]$ have strictly positive coefficients across their full degree ranges. Note that $M_i \ge 1$ guarantees $\deg \bar{V}_i \ge 1$ even when $q_i = q_{i-1}$, and $\deg q_i^* \ge 1$ since $\deg q_i \ge 1$. Define $U_i(t) := t q_i(t) h_i^{(U)}(t) \in tK_+[t]$.

Fix strictly ordered target radii $\rho < \varrho_{s-1} < \dots < \varrho_1 < \sigma \lambda_1$ with pairwise disjoint $\eta$-intervals $(\varrho_i - \eta, \varrho_i + \eta) \subset (\rho, \sigma \lambda_1)$. Since $a'_i < \rho$, every root of $q_i^* = q_i h_i^{(D)}$ satisfies $|\zeta| \ge 1/\rho$. For sufficiently large $m$ (to be fixed in Step~2), apply Lemma~\ref{lem:prim_mult} inductively for $i = 1, \dots, s - 1$ (with $\rho_* = \rho$, $q^* = q_i^*$, target $\varrho_i$, and forbidden set $\mathcal{F}_i$ consisting of all roots of $q$, all roots $-1/a_\ell, -1/a'_\ell$, and all roots of prior $\widehat{D}_1, \dots, \widehat{D}_{i-1}$) to obtain primitive polynomials $D_i(t) \in t^{m+1} K_+[t]$ satisfying:
\begin{itemize}[leftmargin=1.8em, itemsep=1pt]
  \item $1 - D_i(t) = q_i(t) h_i^{(D)}(t) \widehat{D}_i(t)$ with $\widehat{D}_i(t) \in 1 + tK[t]$ coprime to $q$, all $h_\ell^{(U)}, h_\ell^{(D)}$, and all $\widehat{D}_j$ ($j \neq i$);
  \item $\rho < \rho_{D_{s-1}} < \dots < \rho_{D_1} < \sigma \lambda_1 < \lambda_1$ (Figure~\ref{fig:pole_shells}(a)), which implies $q(1/\rho_{D_i}) < 0$ for every $1 \le i \le s - 1$ (since $1 - \lambda_1/\rho_{D_i} < 0$ while every remaining real factor and conjugate pair of $q(1/\rho_{D_i})$ is positive);
  \item $\sum_{i=1}^{s-1} \|D_i(u/\lambda_1)\|_\sigma \to 0$ as $m \to \infty$.
\end{itemize}

\emph{Step 2 (Global positivity of $\alpha_n > 0$).}
Fix $N \ge 10$ sufficiently large that $e^{-2/N} > \sigma$ and the peeled product $P(t) = \prod_{j=1}^R (1 - w_j t^{k_j})$ ($w_j \le (\rho/2)^{k_j} < \rho_{D_{s-1}}^{k_j}$) from \cite[Lemma~2.2]{Goel2026BH1} yields error series $H(u)$ in \cite[Lemma~2.3(2)]{Goel2026BH1} with $\|H\|_\sigma < \frac{1}{48 C_1 N}$ and $\le \frac{1}{400 N}$. Now fix $m \ge \max(2N, \deg q)$ sufficiently large that the series $\widetilde{D}(u) := \prod_{i=1}^{s-1} (1 - D_i(u/\lambda_1))^{-1} \in 1 + u^{m+1}\mathbb{R}_{\ge 0}[[u]]$ obeys $\|\widetilde{D} - 1\|_\sigma < \frac{1}{60 C_1 N}$ (so the combined error $H_{\mathrm{tot}} := H + (\widetilde{D} - 1) + H(\widetilde{D} - 1)$ satisfies $\|H_{\mathrm{tot}}\|_\sigma < \frac{1}{24 C_1 N}$ and $\le \frac{1}{200 N}$). Notice that $m \ge \max(2N, \deg q)$ guarantees both $\deg D_1 = m + 1 + 2\deg q_1^* > \deg q$ and that the series
\[
  \frac{q(t)}{P(t)\prod_{i=1}^{s-1}(1 - D_i(t))} \;=\; 1 - \sum_{n=N+1}^\infty b_n^{\mathrm{tot}} t^n \;=\; \Phi_N(\lambda_1 t)\bigl(1 + H_{\mathrm{tot}}(\lambda_1 t)\bigr)
\]
agrees with $q(t)/P(t) = 1 - \sum_{n=N+1}^\infty b_n t^n$ on all degrees $n \in [N+1, 2N]$ (so $b_n^{\mathrm{tot}} = b_n$ on $[N+1, 2N]$). Choosing $d_0(t) = \sum_{n=N+1}^{2N} d_{0,n} t^n \in t^{N+1} K_+[t]$ with $d_{0,n} \in (\frac{2}{5} b_n, \frac{1}{2} b_n)$ via \cite[Proposition~2.4]{Goel2026BH1} (as noted in the Companion Interface) yields a primitive $d_0$ whose dominant root $1/\mu$ satisfies $\sigma \lambda_1 < e^{-2/N}\lambda_1 < \mu < \lambda_1$ and proves that
\[
  F(t) \;:=\; \frac{q(t)}{P(t)(1 - d_0(t))\prod_{i=1}^{s-1}(1 - D_i(t))} \;=\; 1 - \sum_{n=1}^\infty \alpha_n t^n
\]
satisfies $\alpha_1 = \dots = \alpha_N = 0$ and $\alpha_n \in K_+$ for \emph{all} $n \ge N + 1$, with unique simple minimum-modulus pole $1/\mu$. Fix $N, m, P, d_0, D_1, \dots, D_{s-1}, h_\ell^{(U)}, h_\ell^{(D)}$ permanently before selecting $L \gg 1$ below.

\emph{Step 3 ($(R + s + 1) \times (R + s + 1)$ matrix and inductive Poincar\'e-remainder peeling).}
With $0$-based rows and columns $0, 1, \dots, R+s$, consider the polynomial matrix (Figure~\ref{fig:pole_shells}(b))
{\small\begin{equation}
  I - \widetilde{\mathcal{B}}(t) \;:=\;
  \setlength{\arraycolsep}{2.0pt}
  \left(\begin{array}{cccccc|cccc}
    1 - a(t) & -t^{L-1} & 0 & \cdots & 0 & 0 & 0 & 0 & \cdots & 0 \\
    -t v_1(t) & 1 - w_1 t^{k_1} & -t^{k_1} & \cdots & 0 & 0 & 0 & 0 & \cdots & 0 \\
    \vdots & & \ddots & \ddots & & \vdots & \vdots & \vdots & & \vdots \\
    -t v_R(t) & 0 & 0 & \cdots & 1 - w_R t^{k_R} & -t^{k_R} & 0 & 0 & \cdots & 0 \\
    -t v_0(t) & 0 & 0 & \cdots & 0 & 1 - d_0(t) & -U_1(t) & 0 & \cdots & 0 \\ \hline
    -t v_{*,1}(t) & 0 & 0 & \cdots & 0 & 0 & 1 - D_1(t) & -U_2(t) & \cdots & 0 \\
    \vdots & \vdots & & & \vdots & \vdots & \vdots & & \ddots & -U_{s-1}(t) \\
    -t v_{*,s-1}(t) & 0 & 0 & \cdots & 0 & 0 & 0 & 0 & \cdots & 1 - D_{s-1}(t)
  \end{array}\right).
  \label{eq:derog_matrix}
\end{equation}}
For $L \gg 1$, set $M := L + \deg P$ and peel rows $0, \dots, R$ exactly as in \cite[Lemma~2.5, Step~2]{Goel2026BH1} (setting $R_0(t) := \sum_{m=0}^\infty \alpha_{L+m} t^m$ and inductively $v_j := \trunc_{< k_j}(R_{j-1})$, $R_j := t^{-k_j}((1 - w_j t^{k_j}) R_{j-1} - v_j)$ for $j = 1, \dots, R$; since $\rho_{D_1} < \mu$, $1/\mu$ remains the unique minimum-modulus pole of $R_0$ despite $\prod_{j=1}^{s-1}(1 - D_j)$, giving $a(t) = \sum_{n=1}^{L-1} \alpha_n t^n$ and $v_1, \dots, v_R \in K_+[t]$ for $L \gg 1$), arriving at the rational remainder $S_1(t) := (1 - d_0(t)) R_R(t) \in K(t)$ obeying $t^M S_1(t) = G_1(t) - q(t)/\prod_{j=1}^{s-1}(1 - D_j(t))$ for a polynomial $G_1(t) \in K[t]$.

Set $\ell_0 := 1$, $q_0^* := 1$, $\Delta_i(t) := \prod_{j=i}^{s-1} h_j^{(D)}(t)\widehat{D}_j(t)$, and $\Delta_i^*(t) := \Delta_i(t)/(1 - \rho_{D_i} t)$ (note $(1 - \rho_{D_i} t) \mid \widehat{D}_i(t)$ since $1/\rho_{D_i} \in (0, 1/\rho)$ is not a root of $q_i$ or $h_i^{(D)}$), identifying $v_0$ in~\eqref{eq:derog_matrix} with $v_{*,0}$ constructed below. Fix radii $\eta_i \in (\max\{|\xi|^{-1} : (h_{i-1}^{(D)}\Delta_i^*)(\xi) = 0\},\; \rho_{D_i})$ independently of $L$ (valid because every root of $h_{i-1}^{(D)}\Delta_i^*$ has modulus strictly greater than $1/\rho_{D_i}$). Let $P_{\max, i}$ and $T_i := P_{\max, i} + 1 + \deg q_{i-1}^*$ be the explicit $L$-independent degree bounds defined recursively in Lemma~\ref{lem:app_peeling} of Appendix~\ref{app:peeling}, and write $\bar{v}_{i,r} := [t^r]\bar{V}_i$ and $q_{i-1,a}^* := [t^a]q_{i-1}^*$.

The idea of the inductive peel is simple: at stage $i$, we factor out the positive multiple $q_{i-1}^*$ from $S_i = q_{i-1}^* \widehat{S}_i$ so that subtracting a positive remainder $v_{*,i-1}$ divisible by $q_{i-1}^*$ leaves $S_i - v_{*,i-1}$ divisible by $U_i = t q_i h_i^{(U)}$; dividing by $U_i$ simultaneously clears the spurious pole $h_{i-1}^{(D)}$ carried from stage $i - 1$, and multiplying by $1 - D_i$ cancels the dominant pole $1/\rho_{D_i}$ to launch stage $i + 1$. Inductively for $i = 1, \dots, s - 1$, we construct $v_{*,i-1}(t) \in K_{\ge 0}[t]$ divisible by $q_{i-1}^*(t)$ and $S_{i+1}(t) \in K(t)$: for $i \le s - 2$, $S_{i+1}(t) = q_i^*(t)\widehat{S}_{i+1}(t)$ propagates the two invariants below (verified at base $i = 1$ and propagated from $i$ to $i+1$ in Lemma~\ref{lem:app_peeling}(1)--(2) of Appendix~\ref{app:peeling}), while at the terminal step $i = s - 1$, $S_s(t) = v_{*,s-1}(t) \in K_{\ge 0}[t]$ terminates as a polynomial divisible by $q_{s-1}(t)$ (Lemma~\ref{lem:app_peeling}(3)):
\begin{enumerate}[label=\textup{(IH\arabic*)}, leftmargin=3.0em, itemsep=1pt]
  \item $t^M (\prod_{\ell=1}^{i-1} U_\ell(t)) S_i(t) = G_i(t) - q(t)/\prod_{j=i}^{s-1}(1 - D_j(t))$ for a polynomial $G_i(t) \in K[t]$; by the inductive step below (and $S_1 = (1 - d_0)R_R$ at $i = 1$), the denominator of $\widehat{S}_i(t) := S_i(t)/q_{i-1}^*(t) \in K(t)$ divides $h_{i-1}^{(D)}(t)\Delta_i(t)$ (introducing no poles at $h_\ell^{(U)}$, $q_\ell$, or $t = 0$), while at roots of $\Delta_i$ the telescoping identity cancels every $q$-factor via $(\prod_{\ell=1}^{i-1} q_\ell)\, q_{i-1} \prod_{j=i}^{s-1} q_j = q_{i-1} q_1 \cdots q_{s-1} \mid q_1 \cdots q_s = q$ (since $q_{i-1} \mid q_s$), giving the partial-fraction decomposition over $\mathbb{R}(t)$
  \[
    \widehat{S}_i(t) \;=\; \Poly_i(t) \;+\; \frac{\widehat{C}_i \rho_{D_i}^M}{1 - \rho_{D_i} t} \;+\; \frac{Q_i(t)}{h_{i-1}^{(D)}(t)\Delta_i^*(t)}
    \qquad \bigl(\deg Q_i < \deg(h_{i-1}^{(D)}\Delta_i^*)\bigr),
  \]
  with $\widehat{C}_i > 0$, $\deg \Poly_i \le P_{\max, i}$ (independent of $L$), and $\|Q_i\|_\infty = O(\eta_i^M)$ uniformly in $M$;
  \item $[t^n] S_i(t) = 0$ for $0 \le n < \ell_{i-1} - 1$, $[t^n] S_i(t) > 0$ for all $n \ge \ell_{i-1} - 1$ (for $L \gg 1$), and $[t^n]\widehat{S}_i(t) = \widehat{C}_i \rho_{D_i}^{M + n} + O(\eta_i^{M + n})$ for all $n > P_{\max, i}$.
\end{enumerate}

At step $i \in \{1, \dots, s - 1\}$, fix the $L$-independent truncation threshold $\ell_i := T_i + \deg q_{i-1}^* + 1 > P_{\max, i}$. Because $\ell_i > \deg \Poly_i$, truncating $\widehat{S}_i$ below degree $\ell_i$ absorbs $\Poly_i$ completely, leaving a strictly proper $K$-rational quotient
\begin{equation}
  t^{-\ell_i}\bigl(\widehat{S}_i(t) - \trunc_{< \ell_i}(\widehat{S}_i(t))\bigr)
  \;=\; \frac{P_{\mathrm{tot}, i}(t)}{h_{i-1}^{(D)}(t)\Delta_i(t)}
  \;=\; \frac{\widehat{C}_i \rho_{D_i}^{M + \ell_i}}{1 - \rho_{D_i} t} \;+\; \frac{P_{E,i}(t)}{h_{i-1}^{(D)}(t)\Delta_i^*(t)},
  \label{eq:tail_split}
\end{equation}
where $\deg P_{\mathrm{tot}, i} < \deg(h_{i-1}^{(D)}\Delta_i)$, $\deg P_{E,i} < \deg(h_{i-1}^{(D)}\Delta_i^*)$, and $\|P_{E,i}\|_\infty = O(\eta_i^M)$ (since dividing $Q_i$ by $h_{i-1}^{(D)}\Delta_i^*$, discarding degrees $< \ell_i$, and re-multiplying by $t^{-\ell_i} h_{i-1}^{(D)}\Delta_i^*$ defines a fixed linear map $Q_i \mapsto P_{E,i}$ independent of $M$).

\emph{$K$-rationality descent via B\'ezout uniqueness:} Because the Poincar\'e positive remainder $W_{\mathrm{pos}, i}$ below carries real irrational coefficients depending on $\rho_{D_i}$, we descend back to $K[t]$ by B\'ezout uniqueness. Since $\bar{V}_i \in K[t]$ and $h_{i-1}^{(D)}\Delta_i \in K[t]$ are coprime by Step~1, B\'ezout's identity and Euclidean division over $K[t]$ produce \emph{unique} polynomials $W_{\mathrm{tot}, i}, Q_{\mathrm{tot}, i} \in K[t]$ with $\deg W_{\mathrm{tot}, i} < \deg \bar{V}_i$ and $\deg Q_{\mathrm{tot}, i} < \deg(h_{i-1}^{(D)}\Delta_i)$ satisfying
\[
  \frac{P_{\mathrm{tot}, i}(t)}{h_{i-1}^{(D)}(t)\Delta_i(t)} \;=\; W_{\mathrm{tot}, i}(t) \;+\; \bar{V}_i(t)\,\frac{Q_{\mathrm{tot}, i}(t)}{h_{i-1}^{(D)}(t)\Delta_i(t)} \qquad \text{in } K(t).
\]
Over $\mathbb{R}(t)$, apply the exact one-line Poincar\'e positive-remainder identity
\begin{equation}
  \frac{1}{1 - \rho_{D_i} t} \;=\; W_{\mathrm{pos}, i}(t) \;+\; \frac{\bar{V}_i(t)}{\bar{V}_i(1/\rho_{D_i})(1 - \rho_{D_i} t)},
  \qquad
  W_{\mathrm{pos}, i}(t) \;:=\; \frac{\bar{V}_i(1/\rho_{D_i}) - \bar{V}_i(t)}{\bar{V}_i(1/\rho_{D_i})(1 - \rho_{D_i} t)},
  \label{eq:poincare_rem}
\end{equation}
whose coefficients $[t^j] W_{\mathrm{pos}, i} = \frac{1}{\bar{V}_i(1/\rho_{D_i})}\sum_{r=j+1}^{\deg \bar{V}_i} \bar{v}_{i,r}\rho_{D_i}^{j-r}$ are strictly positive for all $0 \le j < \deg \bar{V}_i$ (nonempty since $\deg \bar{V}_i \ge 1$). Similarly, B\'ezout division of $P_{E,i}$ by $\bar{V}_i$ modulo $h_{i-1}^{(D)}\Delta_i^*$ over $\mathbb{R}[t]$ yields unique $\deg W_{E,i} < \deg \bar{V}_i$ and $\deg Q_{E,i} < \deg(h_{i-1}^{(D)}\Delta_i^*)$ with $\|W_{E,i}\|_\infty, \|Q_{E,i}\|_\infty = O(\eta_i^M)$. By uniqueness of the strictly proper remainder decomposition over $\mathbb{R}(t)$,
\begin{align*}
  W_{\mathrm{tot}, i}(t) &\;=\; \widehat{C}_i \rho_{D_i}^{M + \ell_i} W_{\mathrm{pos}, i}(t) + W_{E,i}(t) \;\in\; K[t], \\
  \frac{Q_{\mathrm{tot}, i}(t)}{h_{i-1}^{(D)}(t)\Delta_i(t)} &\;=\; \frac{\widehat{C}_i \rho_{D_i}^{M + \ell_i}}{\bar{V}_i(1/\rho_{D_i})(1 - \rho_{D_i} t)} + \frac{Q_{E,i}(t)}{h_{i-1}^{(D)}(t)\Delta_i^*(t)}.
\end{align*}
Define $\widehat{v}_{i-1}(t) := \trunc_{< \ell_i}(\widehat{S}_i(t)) + t^{\ell_i} W_{\mathrm{tot}, i}(t) \in K[t]$ and $v_{*,i-1}(t) := q_{i-1}^*(t)\widehat{v}_{i-1}(t) \in K[t]$. Then $q_{i-1} \mid q_{i-1}^* \mid v_{*,i-1}$, $[t^n]v_{*,i-1} = [t^n]S_i$ vanishes for $n < \ell_{i-1} - 1$ and is strictly positive on $[\ell_{i-1} - 1, \ell_i - 1]$, and for every $n \in [\ell_i, \ell_i + \deg q_{i-1}^* + \deg \bar{V}_i - 1]$ each nonzero summand $q_{i-1, a}^* [t^{n-a}]\widehat{v}_{i-1}$ has $n - a \ge \ell_i - \deg q_{i-1}^* = T_i + 1 > P_{\max, i}$ (using \textup{(IH2)} when $n - a < \ell_i$, and $W_{\mathrm{pos},i} > 0$ dominating $\|W_{E,i}\|_\infty = O(\eta_i^M)$ when $n - a \ge \ell_i$, with at least one active summand at each such degree by the contiguous supports of $q_{i-1}^*$ and $\widehat{v}_{i-1}$), making $[t^n]v_{*,i-1} > 0$ on its entire support for $L \gg 1$.

Because $q_{i-1}(t)\cdot t\cdot \bar{V}_i(t) = U_i(t)$, subtracting $v_{*,i-1}(t)$ from $S_i(t)$ and dividing by $U_i(t)$ cancels $U_i(t)$ and clears the spurious factor $h_{i-1}^{(D)}(t)$ from the denominator identically:
\begin{equation}
  R_{*,i-1}(t) \;:=\; \frac{S_i(t) - v_{*,i-1}(t)}{U_i(t)}
  \;=\; t^{\ell_i - 1}\!\left(\frac{h_{i-1}^{(D)}(t)\,\widehat{C}_i \rho_{D_i}^{M + \ell_i}}{\bar{V}_i(1/\rho_{D_i})(1 - \rho_{D_i} t)} \;+\; \frac{Q_{E,i}(t)}{\Delta_i^*(t)}\right) \;\in\; K(t).
  \label{eq:R_star}
\end{equation}
Set $S_{i+1}(t) := (1 - D_i(t)) R_{*,i-1}(t) = q_i^*(t)\widehat{S}_{i+1}(t)$, where $\widehat{S}_{i+1}(t) = \widehat{D}_i(t) R_{*,i-1}(t) \in K(t)$. By Lemma~\ref{lem:app_peeling} in Appendix~\ref{app:peeling}, for $i < s - 1$ both \textup{(IH1)} and \textup{(IH2)} hold at $i + 1$ uniformly in $M$ (including at the newly introduced spurious pole $h_i^{(D)}(t) = 0$), and at the final step $i = s - 1$ multiplying $R_{*,s-2}(t)$ by $1 - D_{s-1}(t) = q_{s-1}(t)(1 - \rho_{D_{s-1}} t)\Delta_{s-1}^*(t)$ cancels every pole, producing a nonzero polynomial $v_{*,s-1}(t) := S_s(t) \in K_{\ge 0}[t]$ divisible by $q_{s-1}(t)$ with every coefficient on its support strictly positive for $L \gg 1$ (since the error term's degree does not exceed that of the positive main term by Lemma~\ref{lem:app_peeling}(3)).

\emph{Step 4 (Exact determinant, $\SL_2(K[t,t^{-1}])$ Smith Normal Form, and subdivision).}
Expanding $\det(I - \widetilde{\mathcal{B}}(t))$ along column~$0$ and telescoping $(1 - w_r t^{k_r}) R_{r-1} = v_r + t^{k_r} R_r$ ($1 \le r \le R$) and $S_i = v_{*,i-1} + U_i R_{*,i-1}$ ($1 \le i \le s - 1$, noting that $t^{L-1} t^{\deg P} U_1 \cdots U_i \cdot t v_{*,i} = t^M U_1 \cdots U_i v_{*,i}$) gives $\det(I - \widetilde{\mathcal{B}}(t)) = q(t) = q_1 \cdots q_s$ identically.

Clearing the $(R+1)\times(R+1)$ lower-bidiagonal block of superdiagonal units $-t^{L-1}, -t^{k_1}, \dots, -t^{k_R}$ over $K[t, t^{-1}]$ (exactly as in Theorem~\ref{thm:cyclic}) leaves rows $R+2, \dots, R+s$ and columns $R+2, \dots, R+s$ untouched and replaces the $(R+1, 0)$ entry by its Schur complement $F_1(t) \in K[t, t^{-1}]$, reducing $I - \widetilde{\mathcal{B}}(t)$ over $K[t, t^{-1}]$ to $I_{R+1} \oplus \mathcal{M}(t)$, where (indexing rows and columns of $\mathcal{M}(t)$ by $1, \dots, s$)
\[
  \mathcal{M}(t) \;=\;
  \begin{pmatrix}
    F_1(t) & -U_1(t) & 0 & \cdots & 0 \\
    -t v_{*,1}(t) & 1 - D_1(t) & -U_2(t) & \cdots & 0 \\
    \vdots & \vdots & \ddots & \ddots & \vdots \\
    -t v_{*,s-2}(t) & 0 & \cdots & 1 - D_{s-2}(t) & -U_{s-1}(t) \\
    -t v_{*,s-1}(t) & 0 & \cdots & 0 & 1 - D_{s-1}(t)
  \end{pmatrix}
  \;\in\; M_s(K[t, t^{-1}])
\]
has $\det \mathcal{M}(t) = \pm t^{-(M - 1)} q_1 \cdots q_s$. We prove by induction on $s \ge 1$ that any $s \times s$ matrix $\mathcal{M}(t)$ over $K[t, t^{-1}]$ of this lower-left and upper-bidiagonal form—with diagonal entries $F_1, q_1 \tilde{D}_1, \dots, q_{s-1}\tilde{D}_{s-1}$, superdiagonal entries $\pm q_1 \widetilde{W}_1, \dots, \pm q_{s-1}\widetilde{W}_{s-1}$, column-$1$ entries $g_i$ ($2 \le i \le s$) divisible by $q_{i-1}$, $\det\mathcal{M}(t) = \pm t^c q_1 \cdots q_s$ ($c \in \mathbb{Z}$), $\gcd(\widetilde{W}_1 \cdots \widetilde{W}_r, \tilde{D}_r) = 1$, and $\gcd(q_{s-1}, \prod_{j=1}^{s-1} \tilde{D}_j) = 1$—obeys $\SNF_{K[t,t^{-1}]}(\mathcal{M}(t)) = \operatorname{diag}(q_1, \dots, q_s)$:
\begin{itemize}[leftmargin=1.8em, itemsep=2pt]
  \item For $s = 1$, $\mathcal{M}(t) = (F_1(t)) = (\pm t^c q_1(t))$ is a unit multiple of $q_1(t)$ in $K[t, t^{-1}]$.
  \item For $s \ge 2$, set $Q^* := q_1 \cdot (q_1 q_2 \cdots q_{s-1})$. Since $q_1 \mid q_2 \mid \cdots \mid q_s$, we have $Q^* \mid \det\mathcal{M}(t)$, and in the column-$1$ expansion of $\det\mathcal{M}(t)$, each off-diagonal term from row $r + 1$ ($1 \le r \le s - 1$, entry $g_{r+1}$ divisible by $q_r$) is divisible by $(q_1 \cdots q_r) \cdot q_r \cdot (\prod_{j > r} q_j) = q_r (q_1 \cdots q_{s-1})$, hence by $Q^*$. Meanwhile the diagonal term is $F_1 (q_1 \cdots q_{s-1})\prod_{j=1}^{s-1} \tilde{D}_j$. Cancelling $q_1 \cdots q_{s-1}$ forces $q_1 \mid F_1 \prod_{j=1}^{s-1} \tilde{D}_j$ in the PID $K[t, t^{-1}]$; since $q_1 \mid q_{s-1}$ and $\gcd(q_{s-1}, \prod_{j=1}^{s-1} \tilde{D}_j) = 1$, this forces $q_1 \mid F_1$ unconditionally (even for arbitrary prime-power multiplicities).
  \item Write $\mathcal{M} = q_1 \mathcal{M}^{(1)}$. In $\mathcal{M}^{(1)}$, column~$2$ has coprime entries $\epsilon_1 \widetilde{W}_1$ ($\epsilon_1 \in \{\pm 1\}$) and $\tilde{D}_1$ (with $(2,3)$-entry $\epsilon_2 \frac{q_2}{q_1}\widetilde{W}_2$). Choosing $\alpha, \beta \in K[t, t^{-1}]$ with $\alpha(\epsilon_1 \widetilde{W}_1) + \beta\tilde{D}_1 = 1$, the matrix $E := \bigl(\begin{smallmatrix} \alpha & \beta \\ -\tilde{D}_1 & \epsilon_1\widetilde{W}_1 \end{smallmatrix}\bigr) \in \SL_2(K[t,t^{-1}])$ acts on rows $(1, 2)$ to turn column~$2$ into $(1, 0, \dots, 0)^T$ while setting entry $(2, 3)$ to $\epsilon_1\epsilon_2 \frac{q_2}{q_1}(\widetilde{W}_1 \widetilde{W}_2)$. Clearing row~$1$ using pivot $(1, 2) = 1$ yields $\operatorname{diag}(1) \oplus \mathcal{M}'(t)$, where $\mathcal{M}'(t)$ satisfies the exact same induction hypotheses for $q_2/q_1 \mid \cdots \mid q_s/q_1$ with $\widetilde{W}'_1 := \widetilde{W}_1 \widetilde{W}_2$ and $\widetilde{W}'_r := \widetilde{W}_{r+1}$ ($r \ge 2$), maintaining $\gcd(\widetilde{W}'_1 \cdots \widetilde{W}'_r, \tilde{D}_{r+1}) = \gcd(\widetilde{W}_1 \cdots \widetilde{W}_{r+1}, \tilde{D}_{r+1}) = 1$ and $\gcd(q_{s-1}/q_1, \prod_{j=2}^{s-1} \tilde{D}_j) = 1$.
\end{itemize}
Applying this induction with $\widetilde{W}_r := t h_r^{(U)}$ and $\tilde{D}_r := h_r^{(D)}\widehat{D}_r$ (coprime by Step~1) proves $\SNF_{K[t,t^{-1}]}(I - \widetilde{\mathcal{B}}(t)) = \operatorname{diag}(1, \dots, 1, q_1, \dots, q_s)$.

Finally, retaining degree-$1$ monomials as direct edges and subdividing every monomial $c t^d$ ($d \ge 2$) of $\widetilde{\mathcal{B}}(t)$ into an internally disjoint directed path of length $d$ with edge weights $(c, 1, \dots, 1)$ over $K_+$ yields a scalar matrix $A$ over $K_{\ge 0}$ with $I - tA \sim_{\GL(K[t])} (I - \widetilde{\mathcal{B}}(t)) \oplus I$ (by elementary row and column elimination on the auxiliary path vertices), hence $\SNF_{K[t,t^{-1}]}(I - tA) = \operatorname{diag}(1, \dots, 1, q_1, \dots, q_s)$. The base vertices $0 \to 1 \to \dots \to R+s$ form a forward spine (each $U_i(t) = t q_i h_i^{(U)}$ has $[t^1] U_i = 1 > 0$) closed by the nonzero return edge $t v_{*,s-1}(t)$ back to vertex~$0$, and every subdivided auxiliary path begins and ends at base vertices, so the entire subdivided digraph is strongly connected; the self-cycles of lengths $N+1$ and $N+2$ at vertex~$R+1$ from $d_0(t)$ guarantee primitivity. Thus $A$ is primitive over $K_{\ge 0}$ and its nonsingular part over $K$ is similar over $K$ to $B$.
\end{proof}

\begin{remark}[Singular matrices in Theorem~\ref{thm:derog}]
\label{rem:singular_derog}
If $B \in M_n(K)$ is singular and its nonsingular part $B_{\mathrm{ns}}$ satisfies the hypotheses of Theorem~\ref{thm:derog}, applying Theorem~\ref{thm:derog} to $B_{\mathrm{ns}}$ yields a primitive matrix $A$ over $K_{\ge 0}$ whose nonsingular part is similar over $K$ to $B_{\mathrm{ns}}$, so $B$ is \textup{SE-}$K$ and \textup{SSE-}$K$ to $A$.
\end{remark}

\section{Primitive Vertex Replacement, Pre-Peeled Realizations, and the Lag-1 Barrier: Proof of Theorem~\texorpdfstring{\ref{thm:prepeel}}{3}}
\label{sec:vertex}

The block-substitution mechanism in Lemma~\ref{lem:vertex} below builds directly on the classical gluing lemma of \v{S}migoc \cite[Lemma~5]{Smigoc2004} and its Jordan-structure extension by Soto \cite[Example~2.1, Theorem~2.2, Theorem~3.1]{Soto2026}. Our additions are: (a)~unconditional \emph{primitivity preservation} even when substituting periodic irreducible blocks into a primitive host $A_0$ of size $m \ge 2$, (b)~explicit \emph{subfield and unital-subring ($\mathcal{R}_{\ge 0}$) entry control}, and (c)~coupling vertex replacement with Pre-Peeled Spectral Realization (Proposition~\ref{prop:prepeel}) to reach sharp trace thresholds, constructive $\mathbb{Z}[1/2, \gamma]_{\ge 0}$ Laffey--Meehan realizations, and repeated positive real eigenvalues.

\begin{lemma}[Primitive \v{S}migoc--Soto vertex-replacement lemma]
\label{lem:vertex}
Let $K \subseteq \mathbb{R}$ be any subfield, and let $A_0 \in M_m(K_{\ge 0})$ be a primitive matrix with $m \ge 2$ and diagonal entries $(A_0)_{ii} = \beta_i \in K_+$ for $1 \le i \le r$ ($1 \le r \le m$). For each $1 \le i \le r$, let $A_i \in M_{n_i}(K_{\ge 0})$ be an irreducible (primitive or periodic) nonnegative matrix with Perron root $\beta_i \in K_+$, strictly positive right and left Perron eigenvectors $u_i, v_i \in K_+^{n_i}$ normalized by $v_i^T u_i = 1$, and $W_i := \ker_K(v_i^T)$. For $r < i \le m$, set $n_i := 1$, $A_i := ((A_0)_{ii})$, $u_i = v_i := (1)$, and $W_i := \{0\}$. Define the block matrix $\mathcal{A} \in M_N(K_{\ge 0})$ ($N := \sum_{i=1}^m n_i$) by
\[
  \mathcal{A}_{ii} := A_i \quad (1 \le i \le m),
  \qquad
  \mathcal{A}_{ij} := (A_0)_{ij}\, u_i v_j^T \quad (i \neq j).
\]
Then $\mathcal{A}$ is unconditionally primitive over $K_{\ge 0}$ and satisfies the exact $K$-similarity
\[
  \mathcal{A} \;\sim_K\; A_0 \;\oplus\; \bigoplus_{i=1}^r A_i|_{W_i}.
\]
In particular, the nonsingular part of $\mathcal{A}$ over $K$ is similar over $K$ to the direct sum of the nonsingular parts of $A_0$ and of $A_i|_{W_i}$ ($1 \le i \le r$), while any nilpotent Jordan blocks accumulate cleanly into the nilpotent part of $\mathcal{A}$.
\end{lemma}

\begin{proof}
Since $A_i \in M_{n_i}(K_{\ge 0})$ is irreducible with simple Perron root $\beta_i \in K_+$, $\ker_K(A_i - \beta_i I)$ is one-dimensional and spanned by a strictly positive eigenvector $u_i \in K_+^{n_i}$; similarly choosing a strictly positive left eigenvector $v_i \in K_+^{n_i}$ and rescaling by $(v_i^T u_i)^{-1} \in K_+$ gives $v_i^T u_i = 1$.

Embedding $u_i$ and $W_i$ in block~$i$ of $K^N$ yields the direct-sum decomposition $K^N = U \oplus W$, where $U := \operatorname{span}_K\{\tilde{u}_1, \dots, \tilde{u}_m\}$ and $W := \bigoplus_{i=1}^r \widetilde{W}_i$. For $w \in W_j$, $v_j^T w = 0$ implies $\mathcal{A}_{ij} w = 0$ ($i \neq j$) and $v_j^T A_j w = \beta_j v_j^T w = 0$, so $\mathcal{A}|_{\widetilde{W}_j} = A_j|_{W_j}$. For $\tilde{u}_j \in U$, $\mathcal{A}_{jj} u_j = \beta_j u_j = (A_0)_{jj} u_j$ and $\mathcal{A}_{ij} u_j = (A_0)_{ij} u_i$ ($i \neq j$), so $\mathcal{A}|_U$ has matrix $A_0$ in the basis $(\tilde{u}_1, \dots, \tilde{u}_m)$. This proves $\mathcal{A} \sim_K A_0 \oplus \bigoplus_{i=1}^r A_i|_{W_i}$.

For primitivity (note that $m \ge 2$ is sharp, since at $m = 1$ substituting a periodic $A_1$ gives $\mathcal{A} = A_1$), observe that whenever $(A_0)_{ij} > 0$ with $i \neq j$, the block $\mathcal{A}_{ij} = (A_0)_{ij} u_i v_j^T$ is entrywise strictly positive, while whenever $(A_0)_{ii} > 0$, every row of $A_i$ has at least one positive entry (by irreducibility with $\beta_i > 0$, or scalar $(A_0)_{ii} > 0$). Hence any walk in the digraph of $A_0$ whose last edge $c \to b$ is off-diagonal lifts to a walk in $\mathcal{A}$ from \emph{every} vertex of block~$a$ to \emph{every} vertex of block~$b$. Because $A_0$ is primitive and $m \ge 2$, every pair of blocks admits such a walk, proving $\mathcal{A}$ is irreducible. Fixing any $a \neq b$, primitivity of $A_0$ gives $M_0 \ge 1$ such that $(A_0^M)_{ab} > 0$ for all $M \ge M_0$; concatenating any length-$M$ walk $a \to \dots \to b$ with a shortest walk $b \to \dots \to c \to a$ of length $s \ge 1$ (which necessarily satisfies $c \neq a$) produces closed walks in $\mathcal{A}$ from $(a, 1)$ to $(a, 1)$ of every length $M + s$ ($M \ge M_0$), proving $\mathcal{A}$ is primitive.
\end{proof}

\begin{remark}[Subring entry control in Lemma~\ref{lem:vertex}]
\label{rem:subring_vertex}
Over any unital subring $\mathcal{R} \subset \mathbb{R}$, if $A_0 \in M_m(\mathcal{R}_{\ge 0})$ and each $A_i \in M_{n_i}(\mathcal{R}_{\ge 0})$ admits eigenvectors $u_i, v_i \in \mathcal{R}_+^{n_i}$ with $v_i^T u_i \in \mathcal{R}^\times$, then normalizing $v_i \leftarrow (v_i^T u_i)^{-1} v_i \in \mathcal{R}_+^{n_i}$ produces a primitive matrix $\mathcal{A} \in M_N(\mathcal{R}_{\ge 0})$ with entries in $\mathcal{R}_{\ge 0}$. The splitting $\mathcal{R}^{n_i} = \mathcal{R} u_i \oplus W_i$ makes $W_i := \ker_{\mathcal{R}}(v_i^T)$ a projective direct summand (automatically free over PIDs, and explicitly free of rank~$1$ for $A_i = \beta_i \bigl(\begin{smallmatrix} 0 & 1 \\ 1 & 0 \end{smallmatrix}\bigr)$ over $\mathbb{Z}[1/2]$ with $W_i = \mathcal{R}(1, -1)^T$), and over $K := \Frac(\mathcal{R})$ we have $\mathcal{A} \sim_K A_0 \oplus \bigoplus_{i=1}^r A_i|_{W_i}$.
\end{remark}

\begin{proposition}[Pre-peeled spectral realization]
\label{prop:prepeel}
Let $\mathcal{R} \subset \mathbb{R}$ be any unital subring with $\mathcal{R} \neq \mathbb{Z}$, let $q_*(t) = \prod_{j=1}^k (1 - \lambda_j t) \in 1 + t\mathcal{R}[t]$ ($k \ge 1$) have Perron root $\lambda_1 > \theta_* := \max_{j \ge 2} |\lambda_j| \ge 0$, and let $\beta_1, \dots, \beta_r \in \mathcal{R}_+$ ($r \ge 1$, repetitions allowed) satisfy $\beta_{\max} := \max_i \beta_i < \lambda_1$. If the pre-peeled power sums $s_n^* := \sum_{j=1}^k \lambda_j^n - \sum_{i=1}^r \beta_i^n$ satisfy Trace Condition~\textup{(3)}, then there exists a primitive matrix $A_0 \in M_m(\mathcal{R}_{\ge 0})$ ($m \ge r + 2$) with $\coker_{\mathcal{R}[t, t^{-1}]}(I - tA_0) \cong \mathcal{R}[t, t^{-1}]/(q_*(t))$ carrying exact diagonal entries $(A_0)_{11} = \beta_1, \dots, (A_0)_{rr} = \beta_r$ (up to permutation).
\end{proposition}

\begin{proof}
Set $P_0(t) := \prod_{i=1}^r (1 - \beta_i t)$, $q^{(0)}(t) := q_*(t)/P_0(t) \in 1 + t\mathcal{R}[[t]]$, $\rho' := \max(\theta_*, \beta_{\max}) \in (0, \lambda_1)$ (strictly positive even at $k = 1$ since $\beta_{\max} > 0$), and $\theta' := \rho'/\lambda_1 \in (0, 1)$. The formal logarithmic derivative of $q^{(0)}(t)$ has coefficients $s_n^*$, which satisfy Condition~(3). Because the proof of \cite[Lemma~2.2]{Goel2026BH1} uses only $q^{(0)} \in 1 + t\mathcal{R}[[t]]$ and Condition~(3), applying it at order $N$ with radius $\rho'$ produces $P_1(t) = \prod_{j=1}^{R_1} (1 - w_j t^{k_j})$ ($w_j \le (\rho'/2)^{k_j}$, $0 \le \tr_m(P_1) \le (\rho')^m/4$ for $m \ge N+1$) such that $F_0(t) := q_*(t)/(P_0(t) P_1(t)) \equiv 1 \pmod{t^{N+1}}$. Its formal logarithm $-\log F_0(u/\lambda_1) = \sum_{m=N+1}^\infty \frac{u^m}{m} + \sum_{m=N+1}^\infty \frac{\tilde{e}_m^*}{m} u^m$ has error terms
\[
  |\tilde{e}_m^*| \;=\; \lambda_1^{-m}\Bigl|\sum_{j=2}^k \lambda_j^m - \sum_{i=1}^r \beta_i^m - \tr_m(P_1)\Bigr| \;<\; (k + r)(\theta')^m.
\]
Hence \cite[Lemma~2.3(2)--(3) and Proposition~2.4]{Goel2026BH1} apply verbatim (with $k$ replaced by $k + r$ and $\tau$ by $\theta'$) for sufficiently large $N$, yielding primitive $d_0(t)$ with dominant root $1/\mu$ satisfying $\rho' < \mu < \lambda_1$ (hence $\beta_i < \mu$ for all $i$) and $\alpha_n \in \mathcal{R}_+$ for all $n \ge N + 1$. Applying \cite[Lemma~2.5 and Proposition~2.6]{Goel2026BH1} to $P(t) := P_0(t) P_1(t)$ ($R = r + R_1$ peeled factors, so $m \ge R + 2 \ge r + 2$) and permuting base vertices $1, \dots, r$ to the first $r$ diagonal positions produces a primitive matrix $A_0 \in M_m(\mathcal{R}_{\ge 0})$ whose length-$1$ self-loops $\beta_1 t, \dots, \beta_r t$ remain untouched diagonal entries $(A_0)_{11} = \beta_1, \dots, (A_0)_{rr} = \beta_r$ by \cite[Proposition~2.6(iii)]{Goel2026BH1}, and whose Laurent cokernel is $\mathcal{R}[t, t^{-1}]/(q_*(t))$ by the proof of Theorem~\ref{thm:cyclic}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:prepeel}]
For $s \ge 2$, since $B_{\mathrm{ns}}$ is nonsingular and satisfies strict Perron Condition~(1), $q_*(t) := \det(I - t B_s^*) \in 1 + tK[t]$ has degree $\dim B_s^* \ge 1$ with all reciprocal roots nonzero and $\lambda_1 > \max_{\lambda \in \spec(B_s^*) \setminus \{\lambda_1\}} |\lambda|$. Proposition~\ref{prop:prepeel} applied to $q_*(t)$ with $\beta_1, \dots, \beta_{s-1}$ yields a primitive host matrix $A_0 \in M_m(K_{\ge 0})$ ($m \ge s + 1 \ge 2$) whose nonsingular part over $K$ is similar to $B_s^*$ and whose first $s - 1$ diagonal entries are $\beta_1, \dots, \beta_{s-1}$. Substituting $A_1, \dots, A_{s-1}$ into $A_0$ via Lemma~\ref{lem:vertex} yields a primitive matrix $\mathcal{A}$ over $K_{\ge 0}$ whose nonsingular part over $K$ is similar to $B_s^* \oplus B_1 \oplus \cdots \oplus B_{s-1} \sim_K B_{\mathrm{ns}}$.
\end{proof}

\begin{figure}[t]
  \centering
  \resizebox{\textwidth}{!}{\begin{tikzpicture}[
  >=Latex,
  font=\footnotesize,
  every node/.style={inner sep=1.5pt}
]
  \definecolor{newFill}{RGB}{18,108,58}
  \definecolor{newDraw}{RGB}{10,72,38}
  \definecolor{tealFill}{RGB}{152,216,178}
  \definecolor{amberDraw}{RGB}{145,78,0}
  \definecolor{forbFill}{RGB}{248,216,216}
  \definecolor{forbDraw}{RGB}{188,36,36}
  \definecolor{blueCol}{RGB}{0,104,174}
  \definecolor{certBlue}{RGB}{0,82,162}

  \begin{scope}[shift={(0.0, 0.0)}]
    \node[font=\footnotesize\bfseries] at (3.35, 5.78) {(a) Primitive \v{S}migoc--Soto replacement (Lemma~\ref{lem:vertex})};

    \node[font=\scriptsize\bfseries, text=newDraw] at (1.30, 5.14) {Primitive host $A_0$};
    \node[circle, draw=newDraw, thick, fill=tealFill!65, minimum size=20pt, font=\scriptsize\bfseries] (h1) at (1.30, 3.85) {$1$};
    \node[circle, draw=blueCol, thick, fill=blueCol!14, minimum size=20pt, font=\scriptsize\bfseries] (h2) at (0.48, 2.05) {$2$};
    \node[circle, draw=blueCol, thick, fill=blueCol!14, minimum size=20pt, font=\scriptsize\bfseries] (h3) at (2.12, 2.05) {$3$};

    \draw[->, thick, newDraw] (h1) .. controls (0.72, 4.70) and (1.88, 4.70) .. (h1)
      node[midway, above=1pt, font=\scriptsize, text=newDraw] {$\beta_1$};
    \draw[->, thick, blueCol] (h1) to[bend right=16] node[left=2pt, font=\fontsize{6.2}{7.0}\selectfont] {$a_{12}$} (h2);
    \draw[->, thick, blueCol!75] (h2) to[bend right=16] node[right=1pt, font=\fontsize{6.0}{6.8}\selectfont] {$a_{21}$} (h1);
    \draw[->, thick, blueCol] (h2) to[bend right=15] node[below=1pt, font=\fontsize{6.2}{7.0}\selectfont] {$a_{23}$} (h3);
    \draw[->, thick, blueCol] (h3) to[bend right=15] node[right=2pt, font=\fontsize{6.2}{7.0}\selectfont] {$a_{31}$} (h1);

    \draw[->, line width=1.4pt, newDraw] (2.52, 3.35) -- (3.42, 3.35)
      node[midway, above=2pt, font=\fontsize{6.0}{6.9}\selectfont, align=center, text=newDraw] {inflate\\vertex $1$};

    \node[font=\scriptsize\bfseries, text=newDraw] at (5.30, 5.14) {Primitive $\mathcal{A}$};
    \node[font=\fontsize{6.0}{6.8}\selectfont, text=newDraw] at (5.30, 4.78) {Irreducible block $A_1$ (Perron $\beta_1$)};
    \draw[newDraw, thick, dashed, rounded corners=6pt, fill=tealFill!35] (3.92, 3.35) rectangle (6.68, 4.56);

    \node[circle, draw=newDraw, thick, fill=white, minimum size=15pt, font=\fontsize{6.1}{7.0}\selectfont] (b1) at (4.48, 3.96) {$1_a$};
    \node[circle, draw=newDraw, thick, fill=white, minimum size=15pt, font=\fontsize{6.1}{7.0}\selectfont] (b2) at (5.30, 3.96) {$1_b$};
    \node[circle, draw=newDraw, thick, fill=white, minimum size=15pt, font=\fontsize{6.1}{7.0}\selectfont] (b3) at (6.12, 3.96) {$1_c$};
    \draw[->, thin, newDraw] (b1) to[bend left=18] (b2);
    \draw[->, thin, newDraw] (b2) to[bend left=18] (b3);
    \draw[->, thin, newDraw] (b3) to[bend left=24] (b1);

    \node[circle, draw=blueCol, thick, fill=blueCol!14, minimum size=20pt, font=\scriptsize\bfseries] (i2) at (4.48, 1.85) {$2$};
    \node[circle, draw=blueCol, thick, fill=blueCol!14, minimum size=20pt, font=\scriptsize\bfseries] (i3) at (6.12, 1.85) {$3$};

    \draw[->, thick, blueCol] (4.28, 3.35) -- (4.28, 2.22)
      node[midway, left=4pt, font=\fontsize{5.9}{6.8}\selectfont, align=right] {$a_{12} u_1 v_2^T$\\[-0.5pt]$> 0$};
    \draw[->, thick, blueCol!75] (4.68, 2.22) -- (4.68, 3.35)
      node[midway, right=2pt, font=\fontsize{5.7}{6.5}\selectfont, align=left] {$a_{21} u_2 v_1^T$\\[-0.5pt]$> 0$};
    \draw[->, thick, blueCol] (i2) to[bend right=14] node[below=1pt, font=\fontsize{6.2}{7.0}\selectfont] {$a_{23}$} (i3);
    \draw[->, thick, blueCol] (6.12, 2.22) -- (6.12, 3.35)
      node[midway, right=3pt, font=\fontsize{5.9}{6.8}\selectfont, align=left] {$a_{31} u_3 v_1^T$\\[-0.5pt]$> 0$};

    \node[font=\fontsize{6.3}{8.2}\selectfont, text=black!85, align=center, fill=tealFill!25, draw=newDraw!50, rounded corners=2pt, inner sep=4.5pt]
      at (3.35, 0.65) {$\mathcal{A} \sim_K A_0 \oplus \textstyle\bigoplus_{i=1}^r A_i|_{W_i}$\\[2.5pt](unconditionally primitive for $m \ge 2$, even if $A_i$ is periodic)};
  \end{scope}

  \begin{axis}[
    at={(8.30cm, 0.62cm)},
    anchor=south west,
    width=6.35cm,
    height=4.72cm,
    scale only axis,
    title={\footnotesize\bfseries (b) Feasibility lens for $\operatorname{diag}(\lambda_1, R_{\pi/2}, R_{\pi/2})$},
    title style={yshift=-2pt},
    xlabel={Perron eigenvalue $\lambda_1$},
    ylabel={Pre-peeled root $\beta_1$},
    xmin=1.50, xmax=4.75,
    ymin=0.95, ymax=4.35,
    xtick={2, 3, 4},
    xticklabels={$2$, $3$, $4$},
    ytick={1.414, 1.732, 2.5, 3.5},
    yticklabels={$\sqrt{2}$, $\sqrt{3}$, $2.5$, $3.5$},
    grid=major,
    grid style={gray!22},
    tick label style={font=\scriptsize},
    label style={font=\scriptsize},
    clip=true
  ]
    \fill[forbFill!75] (axis cs:1.50, 0.95) rectangle (axis cs:2.0, 4.35);
    \fill[forbFill!32] (axis cs:2.0, 0.95) rectangle (axis cs:4.0, 4.35);

    \addplot[domain=2.0:4.75, samples=80, fill=tealFill!90, draw=none] {sqrt(x*x - 2)} |- (axis cs:2.0, 1.41421356) -- cycle;
    \addplot[domain=2.0:4.75, samples=80, very thick, newDraw] {sqrt(x*x - 2)};
    \addplot[domain=2.0:4.75, samples=40, very thick, newDraw] {1.41421356};

    \draw[forbDraw, very thick, dashed] (axis cs:4.0, 0.95) -- (axis cs:4.0, 4.35);
    \draw[forbDraw, thick] (axis cs:2.0, 0.95) -- (axis cs:2.0, 4.35);
    \draw[amberDraw, thick, dashed] (axis cs:1.50, 1.73205) -- (axis cs:4.75, 1.73205);

    \node[star, star points=5, star point ratio=2.2, fill=certBlue, draw=white, thin, inner sep=2.2pt]
      (c6star) at (axis cs:2.1, 1.5) {};

    \draw[<-, thin, certBlue] (c6star) -- (axis cs:2.38, 1.16)
      node[anchor=west, font=\fontsize{5.9}{6.8}\selectfont, text=certBlue, fill=white, fill opacity=0.95, text opacity=1, rounded corners=1.5pt, inner sep=1.2pt]
      {Ex.~6.2 $(2.1, 1.5)$, $D{=}204$};

    \node[font=\fontsize{6.1}{7.1}\selectfont, text=forbDraw, rotate=90] at (axis cs:1.75, 2.75)
      {$s_2 < 0$ (impossible)};

    \node[font=\fontsize{5.9}{6.9}\selectfont, text=forbDraw, align=center, fill=white, fill opacity=0.92, text opacity=1, rounded corners=1.5pt, inner sep=1.8pt]
      at (axis cs:2.96, 3.68) {$R_{\mathrm{rot}}$-invariant lag-1 impossible\\[-0.5pt]($\lambda_1 < 4$, Prop.~\ref{prop:lag1})};

    \node[font=\fontsize{5.6}{6.5}\selectfont, text=newDraw, align=center]
      at (axis cs:3.30, 2.26) {\textbf{Feasible lens}\\$\sqrt{2} < \beta_1 < \sqrt{\lambda_1^2{-}2}$};

    \node[font=\fontsize{5.6}{6.4}\selectfont, text=amberDraw, anchor=north west, fill=white, fill opacity=0.94, text opacity=1, rounded corners=1pt, inner sep=1.2pt]
      at (axis cs:2.70, 1.70) {JLL $n_1 \ge 4$ ($\beta_1 < \sqrt{3}$)};
  \end{axis}
\end{tikzpicture}}
  \caption{Primitive vertex replacement and sharp-boundary complex realization. \emph{Left (a):} Replacing a diagonal self-loop $\beta_1$ of a primitive host $A_0$ ($m \ge 2$, writing $a_{ij} := (A_0)_{ij}$) by an irreducible (possibly periodic) block $A_1$ with entrywise-positive rank-$1$ coupling $a_{ij} u_i v_j^T$ preserves primitivity unconditionally and gives $\mathcal{A} \sim_K A_0 \oplus \bigoplus_i A_i|_{W_i}$ (Lemma~\ref{lem:vertex}). \emph{Right (b):} Exact $(\lambda_1, \beta_1)$ feasibility lens $\sqrt{2} < \beta_1 < \sqrt{\lambda_1^2 - 2}$ for $B = \operatorname{diag}(\lambda_1, R_{\pi/2}, R_{\pi/2})$ (Corollary~\ref{cor:sharp_complex}), opening right at the exact trace threshold $\lambda_1 = 2$ and falling well below the $R_{\mathrm{rot}}$-invariant lag-$1$ impossibility region $\lambda_1 < 4$ (Proposition~\ref{prop:lag1}, where $R_{\mathrm{rot}} := R_{\pi/2} \oplus R_{\pi/2}$), with the Johnson--Loewy--London (JLL) stabilization boundary $\beta_1 < \sqrt{3}$ ($n_1 \ge 4$) dashed in amber and Example~\ref{ex:complex_cert} plotted in blue at $(2.1, 1.5)$ ($D = 204$).}
  \label{fig:vertex_lens}
\end{figure}

\Needspace{7\baselineskip}
We now deduce three concrete applications of Theorem~\ref{thm:prepeel} and Lemma~\ref{lem:vertex}, followed by the rotationally symmetric lag-1 barrier and the exact uncovered frontier.

\begin{corollary}[Sharp-boundary complex derogatory closure]
\label{cor:sharp_complex}
For every real $\lambda_1 > 2$ (setting $K := \mathbb{Q}(\lambda_1)$), the matrix $B = \operatorname{diag}(\lambda_1, R_{\pi/2}, R_{\pi/2})$ (two $1 \times 1$ Jordan blocks at $\pm i$, exact trace threshold $\lambda_1 = 2$ since $s_2(B) = \lambda_1^2 - 4$) is realized constructively via Theorem~\ref{thm:prepeel} by a primitive matrix $\mathcal{A}$ over $K_{\ge 0}$ whose nonsingular part over $K$ is similar to $B$.
\end{corollary}

\begin{proof}
Because $\lambda_1 > 2$, $\sqrt{\lambda_1^2 - 2} > \sqrt{2}$, so we may pick $\beta_1 \in \mathbb{Q}_+ \cap (\sqrt{2}, \sqrt{\lambda_1^2 - 2})$ (Figure~\ref{fig:vertex_lens}(b)). The tuple $(\beta_1, i, -i)$ satisfies $\beta_1 > 1$ and $s_n(\beta_1, i, -i) = \beta_1^n + i^n + (-i)^n > 0$ for all $n \ge 1$ (since $\beta_1^2 > 2$), so Theorem~\ref{thm:cyclic} yields a primitive matrix $A_1 \in M_{n_1}(\mathbb{Q}_{\ge 0})$ (with stabilization dimension $n_1 \ge 4$ whenever $\beta_1 < \sqrt{3}$, as forced by the Johnson--Loewy--London (JLL) inequality $s_1^2 \le n_1 s_2$ \cite{LoewyLondon1978,Johnson1981}) whose restriction $A_1|_{\ker_{\mathbb{Q}}(v_1^T)}$ has nonsingular part similar over $\mathbb{Q}$ to $R_{\pi/2}$. For $B_2^* := \operatorname{diag}(\lambda_1, R_{\pi/2})$, the pre-peeled traces $s_n^* = \lambda_1^n + i^n + (-i)^n - \beta_1^n$ are strictly positive for all odd $n$ and all $n \equiv 0 \pmod{4}$ (as $\lambda_1 > \beta_1$), satisfy $s_2^* = \lambda_1^2 - 2 - \beta_1^2 > 0$, and for $n = 2r \ge 6$ ($r \ge 3$) obey $s_{2r}^* > g_r(\lambda_1^2)$ where $g_r(x) := x^r - (x - 2)^r - 2$ satisfies $g_r(4) = 4^r - 2^r - 2 \ge 54 > 0$ and $g_r'(x) = r(x^{r-1} - (x-2)^{r-1}) > 0$ for $x > 4$. Theorem~\ref{thm:prepeel} concludes the proof. (Existence for $\operatorname{diag}(\lambda_1, R_{\pi/2}^{\oplus m})$ for all $m \ge 2$ and $\lambda_1 > \sqrt{2m}$ also follows from Theorem~\ref{thm:derog}.)
\end{proof}

\begin{corollary}[{Constructive trace-zero Laffey--Meehan realizations over $\mathbb{Z}[1/2, \gamma]_{\ge 0}$}]
\label{cor:laffey_meehan}
For every real $\gamma > 0$, there exists a primitive matrix $\mathcal{A}$ with entries in $\mathbb{Z}[1/2, \gamma]_{\ge 0}$ whose nonsingular part over $K := \mathbb{Q}(\gamma) = \Frac(\mathbb{Z}[1/2, \gamma])$ is similar over $K$ to the nonsingular part of $B_\gamma := \operatorname{diag}(3+\gamma, 3-\gamma, -2, -2, -2)$---namely $B_\gamma$ itself for $\gamma \neq 3$, and $\operatorname{diag}(6, -2, -2, -2)$ at $\gamma = 3$.
\end{corollary}

Here $\gamma$ is the Laffey--Meehan parameter \cite{LaffeyMeehan1999}, often denoted $t$ in the literature. Because every eigenvalue of $B_\gamma$ lies in the dense unital ring $\mathbb{Z}[1/2, \gamma]$, \emph{existence} of a primitive matrix over $\mathbb{Z}[1/2, \gamma]_{\ge 0}$---even up to \textup{SE-}$\mathbb{Z}[1/2, \gamma]$---already follows from Boyle and Handelman \cite[Theorem~3.3]{BoyleHandelman1993}; Corollary~\ref{cor:laffey_meehan} provides a short, elementary, \emph{constructive} realization over $\mathbb{Z}[1/2, \gamma]_{\ge 0}$ for all $\gamma > 0$ yielding explicit matrices such as Example~\ref{ex:lm_cert}, contrasting with Cronin and Laffey's fixed-dimension theorem \cite{CroninLaffey2018} that $B_\gamma$ admits a $5 \times 5$ diagonalizable nonnegative realization if and only if $\gamma \ge 1$. Note that Corollary~\ref{cor:laffey_meehan} asserts similarity of nonsingular parts over $K = \mathbb{Q}(\gamma)$, not integral \textup{SE-}$\mathbb{Z}[1/2,\gamma]$ to the split diagonal matrix $B_\gamma$.

\begin{proof}
Set $\mathcal{R} := \mathbb{Z}[1/2, \gamma]$, which is dense unital in $\mathbb{R}$ since $1/2 \in \mathcal{R}$, and observe that $3 + \gamma > \max(|3 - \gamma|, 2)$ for all $\gamma > 0$. Take the periodic irreducible $2 \times 2$ block $A_{\mathrm{per}} := \bigl(\begin{smallmatrix} 0 & 2 \\ 2 & 0 \end{smallmatrix}\bigr) \in M_2(\mathcal{R}_{\ge 0})$ with Perron root $2$, eigenvectors $u = (1, 1)^T$ and $v = (\frac{1}{2}, \frac{1}{2})^T \in \mathcal{R}_+^2$ ($v^T u = 1$), and $A_{\mathrm{per}}|_{\ker_{\mathcal{R}}(v^T)} = (-2)$.
\begin{itemize}[leftmargin=1.8em, itemsep=2pt]
  \item \emph{Case $\gamma \in (0, \infty) \setminus \{5\}$:} Take $B_3^* := \operatorname{diag}(3+\gamma, 3-\gamma, -2)$ (for $\gamma \neq 3$) or $B_3^* := \operatorname{diag}(6, -2)$ (at $\gamma = 3$). Its eigenvalues are pairwise distinct and nonzero, so $B_3^*$ is cyclic over $K$ with $q_*(t) = \det(I - t B_3^*) \in 1 + t\mathcal{R}[t]$. Pre-peeling $\beta_1 = \beta_2 = 2 \in \mathcal{R}_+$ gives $s_1^* = (3+\gamma) + (3-\gamma) - 2 - 4 = 0$, and for every $n \ge 2$ the Binomial Theorem gives $(3+\gamma)^n + (3-\gamma)^n \ge 2\cdot 3^n$, whence $s_n^* \ge 2\cdot 3^n + (-2)^n - 2\cdot 2^n \ge 2\cdot 3^n - 3\cdot 2^n \ge 6 > 0$. Proposition~\ref{prop:prepeel} over $\mathcal{R}$ followed by substituting two copies of $A_{\mathrm{per}}$ via Lemma~\ref{lem:vertex} and Remark~\ref{rem:subring_vertex} produces $\mathcal{A}$ over $\mathcal{R}_{\ge 0}$.
  \item \emph{Case $\gamma = 5$ ($B_5 = \operatorname{diag}(8, -2, -2, -2, -2)$):} Take cyclic $B_4^* := \operatorname{diag}(8, -2)$ and pre-peel three copies $\beta_1 = \beta_2 = \beta_3 = 2$ over $\mathbb{Z}[1/2]$: $s_1^* = 8 - 2 - 6 = 0$, and for every $n \ge 2$, $s_n^* = 8^n + (-2)^n - 3\cdot 2^n \ge 2^n(4^n - 4) \ge 48 > 0$. Substituting three copies of $A_{\mathrm{per}}$ via Proposition~\ref{prop:prepeel}, Lemma~\ref{lem:vertex}, and Remark~\ref{rem:subring_vertex} yields $\mathcal{A}$ over $\mathbb{Z}[1/2]_{\ge 0} \subset \mathcal{R}_{\ge 0}$. \qedhere
\end{itemize}
\end{proof}

\Needspace{7\baselineskip}
\begin{corollary}[Universal large-Perron derogatory theorem, including repeated positive real eigenvalues]
\label{cor:large_perron}
Let $K \subseteq \mathbb{R}$ be any subfield and let $B \in M_n(K)$ satisfy $B_{\mathrm{ns}} \sim_K (\lambda_1) \oplus B_1 \oplus \cdots \oplus B_s$ ($s \ge 1$, or for $s = 0$ take $\mathcal{A} = (\lambda_1)$) with $\lambda_1 \in K_+$ and each $B_i$ nonsingular and cyclic over $K$ (allowing arbitrary nonzero complex or repeated positive real eigenvalues and arbitrary Jordan block sizes). For each $1 \le i \le s$, define
\[
  \beta_{\min}(B_i) \;:=\; \inf\bigl\{\beta > \max_{\lambda \in \spec(B_i)} |\lambda| : (\beta) \cup \spec(B_i) \text{ satisfies Condition~\textup{(3)}}\bigr\} \;<\; \infty.
\]
Whenever $\sum_{i=1}^s \beta_{\min}(B_i) < \lambda_1$, there exists a primitive matrix $\mathcal{A}$ over $K_{\ge 0}$ whose nonsingular part over $K$ is similar over $K$ to $B_{\mathrm{ns}}$ (so $B$ is \textup{SE-}$K$ and \textup{SSE-}$K$ to $\mathcal{A}$).
\end{corollary}

\begin{proof}
For each $i$, $\beta > (\dim B_i)\max_{\lambda \in \spec(B_i)} |\lambda|$ makes $\beta^n + \tr(B_i^n) > 0$ for all $n \ge 1$, so the defining set is nonempty; it is upward-closed because strictly increasing $\beta$ makes $\beta^n + \tr(B_i^n) > 0$ for every $n \ge 1$, so Condition~\textup{(3)} holds automatically. Pick $\beta_i \in K_+$ with $\beta_i > \beta_{\min}(B_i)$ and $\sum_{i=1}^s \beta_i < \lambda_1$, set $\beta_0 := \lambda_1 - \sum_{i=1}^s \beta_i \in K_+$, and form the strictly positive $(s+1) \times (s+1)$ rank-$1$ host matrix $A_0 := (\beta_0, \beta_1, \dots, \beta_s)^T \mathbf{1}^T \in M_{s+1}(K_+)$ ($m = s + 1 \ge 2$, unique nonzero eigenvalue $\lambda_1$, diagonal entries $\beta_0, \dots, \beta_s$). For each $1 \le i \le s$, $(\beta_i) \oplus B_i$ is nonsingular and cyclic over $K$ satisfying Conditions~(1)--(3), so Theorem~\ref{thm:cyclic} yields a primitive matrix $A_i \in M_{n_i}(K_{\ge 0})$ whose restriction $A_i|_{\ker_K(v_i^T)}$ has nonsingular part similar over $K$ to $B_i$. Substituting $A_1, \dots, A_s$ into positions $1, \dots, s$ of $A_0$ (leaving position~$0$ as scalar $\beta_0$) via Lemma~\ref{lem:vertex} yields $\mathcal{A}$.
\end{proof}

Because $\beta_i > \beta_{\min}(B_i)$ strictly forces $\beta_i + \tr(B_i) > 0$, existence in Corollary~\ref{cor:large_perron} also follows from combining the positive-trace cyclic-cokernel realization \cite{BoyleHandelman1991,BoyleSchmieding2016} with \v{S}migoc \cite{Smigoc2004}, Soto \cite{Soto2026}, and Lemma~\ref{lem:vertex}'s $K$-rational normalization; invoking Theorem~\ref{thm:cyclic} makes the construction elementary and explicit.

To illustrate why rotationally symmetric lag-$1$ polytope constructions cannot reach the sharp trace threshold $\lambda_1 = 2$ (even though asymmetric lag-$1$ realizations can dip below $4$, for instance at $\lambda_1 = 2\sqrt{3} \approx 3.464$ by substituting two copies of $A_1 = \frac{1}{\sqrt{3}}\bigl(\begin{smallmatrix} 1 & 2 & 0 \\ 0 & 1 & 2 \\ 2 & 0 & 1 \end{smallmatrix}\bigr)$ into $A_0 = \sqrt{3}\bigl(\begin{smallmatrix} 1 & 1 \\ 1 & 1 \end{smallmatrix}\bigr)$ via Lemma~\ref{lem:vertex}, yielding a rank-$5$, hence lag-$1$, $6\times 6$ primitive realization), we record a three-line geometric obstruction under $R_{\mathrm{rot}}$-invariance.

\begin{proposition}[Rotationally symmetric lag-1 impossibility barrier]
\label{prop:lag1}
Let $B = \operatorname{diag}(\lambda_1, R_{\pi/2}, R_{\pi/2}) \in M_5(\mathbb{R})$ and set $R_{\mathrm{rot}} := R_{\pi/2} \oplus R_{\pi/2} \in M_4(\mathbb{R})$. Suppose $A = W V \in M_N(\mathbb{R}_{\ge 0})$ is a primitive lag-$1$ realization ($V W = B$, with $V \in M_{5 \times N}(\mathbb{R})$ and $W \in M_{N \times 5}(\mathbb{R})$). After flipping the sign of row~$1$ of $V$ and column~$1$ of $W$ if needed so that row~$1$ of $V$ is a strictly positive left Perron eigenvector of $A$ (since $(e_1^T V)A = e_1^T (VW)V = \lambda_1 (e_1^T V)$ with $(e_1^T V)W = \lambda_1 e_1^T \neq 0$), and normalizing that row to $(1, \dots, 1)$ by positive diagonal scaling $(V, W) \mapsto (VD, D^{-1}W)$, write the columns of $V$ as $(1, \vec{x}_j)^T$ and the rows of $W$ as $(c_i, \vec{y}_i^T)$. If the vertex set $\{\vec{x}_1, \dots, \vec{x}_N\} \subset \mathbb{R}^4$ is $R_{\mathrm{rot}}$-invariant, then necessarily $\lambda_1 \ge 4$.
\end{proposition}

\begin{proof}
From $VW = B$ we have $\sum_{k=1}^N c_k = \lambda_1$ and $\sum_{k=1}^N \vec{x}_k \vec{y}_k^T = R_{\mathrm{rot}}$, while $A = WV \ge 0$ gives $c_i + \langle \vec{y}_i, \vec{x}_j \rangle \ge 0$ for all $i, j$. Put $Q := R_{\mathrm{rot}}^T = -R_{\mathrm{rot}}$. By $R_{\mathrm{rot}}$-invariance, for every $k$ there exists $j(k)$ with $\vec{x}_{j(k)} = R_{\mathrm{rot}}\vec{x}_k = -Q\vec{x}_k$, so $c_k + \langle \vec{y}_k, -Q\vec{x}_k \rangle \ge 0$. Summing over $k = 1, \dots, N$ yields
\[
  4 \;=\; \tr(R_{\mathrm{rot}}^T R_{\mathrm{rot}}) \;=\; \tr(Q R_{\mathrm{rot}}) \;=\; \sum_{k=1}^N \langle \vec{y}_k, Q\vec{x}_k \rangle \;\le\; \sum_{k=1}^N c_k \;=\; \lambda_1. \qedhere
\]
\end{proof}

\begin{remark}[Exact scope covered and remaining uncovered frontier of Conjecture~4.11.1]
\label{rem:frontier}
Together with Boyle and Handelman's all-real theorem \cite[Theorem~3.3]{BoyleHandelman1993} (see \cite[Theorem~4.11.4, Corollary~4.11.5]{BoyleSchmieding2024}), Theorems~\ref{thm:cyclic}--\ref{thm:prepeel} and Corollary~\ref{cor:large_perron} realize: (a)~every cyclic-cokernel matrix over every dense unital $\mathcal{R} \neq \mathbb{Z}$, and in particular every matrix with nonderogatory nonsingular part over every subfield $K \subseteq \mathbb{R}$; (b)~every derogatory matrix over every subfield $K \subseteq \mathbb{R}$ whose nonzero eigenvalues of geometric multiplicity at least~$2$ are negative real or non-real complex; and (c)~every derogatory matrix over $K \subseteq \mathbb{R}$ admitting a valid pre-peeled or large-Perron decomposition (including repeated positive real eigenvalues when $\sum \beta_{\min}(B_i) < \lambda_1$).

The matrices left uncovered are therefore precisely derogatory matrices $B$ possessing at least one \emph{positive real eigenvalue $\beta \in (0, \lambda_1)$ of geometric multiplicity $\ge 2$} that fail to admit a decomposition under Theorem~\ref{thm:prepeel} or Corollary~\ref{cor:large_perron}. Two sharp concrete prototypes satisfy Conditions~(1)--(3) yet fall outside Theorems~\ref{thm:cyclic}--\ref{thm:derog}, Corollary~\ref{cor:large_perron}, and every cyclic-block decomposition in Theorem~\ref{thm:prepeel}:
\begin{enumerate}[label=\textup{(\roman*)}, leftmargin=2.4em, itemsep=1pt]
  \item Over $K = \mathbb{R}$ (where \cite{BoyleHandelman1993} covers all-real spectra): $B^{(1)} := \operatorname{diag}(\frac{5}{2}, 1, 1, 2R_{\pi/2})$ (eigenvalues $\frac{5}{2}, 1, 1, \pm 2i$, with $s_1 = \frac{9}{2}$, $s_2 = \frac{1}{4}$, $s_n > 0$ for all $n \ge 1$). In any cyclic-block splitting under Theorem~\ref{thm:prepeel}, putting $(1)$ alone into $B_1$ forces $s_2^* = -\frac{3}{4} - \beta_1^2 < 0$, placing both $(1)$ blocks into $B_1, B_2$ forces $s_2^* = -\frac{7}{4} - \beta_1^2 - \beta_2^2 < 0$, and placing $\operatorname{diag}(1, 2R_{\pi/2})$ or $2R_{\pi/2}$ into $B_1$ forces $s_2(A_1) \ge 0 \implies \beta_1 \ge \sqrt{7} > \frac{5}{2} = \lambda_1$. (Placing all of $\operatorname{diag}(1, 1, 2R_{\pi/2})$ into a single non-cyclic summand $B_1$ allows $\beta_1 \in (\sqrt{6}, \frac{5}{2})$, which is circular since realizing $\operatorname{diag}(\beta_1, 1, 1, 2R_{\pi/2})$ faces the exact same open obstruction.)
  \item Over $K = \mathbb{Q}$ (all-real, trace-zero, with simple irrational eigenvalues): $B^{(2)} := \operatorname{diag}(6, 1, 1) \oplus \bigl(\begin{smallmatrix} -4 & 2 \\ 1 & -4 \end{smallmatrix}\bigr)$, whose eigenvalues $6, 1, 1, -4 \pm \sqrt{2}$ satisfy $6 > 4 + \sqrt{2}$, $s_1 = 0$, and $s_n > 0$ for all $n \ge 2$ ($s_2 = 74$, $s_3 = 42$). Over $\mathbb{Q}$, the quadratic block $C := \bigl(\begin{smallmatrix} -4 & 2 \\ 1 & -4 \end{smallmatrix}\bigr)$ is irreducible: placing $(1)$ into $B_1$ forces $s_1^* = -1 - \beta_1 < 0$, placing $(1) \oplus C$ or $C$ into $B_1$ forces $\tr(A_1) \ge 0 \implies \beta_1 \ge 7 > 6 = \lambda_1$, and even placing the non-cyclic block $\operatorname{diag}(1, 1) \oplus C$ into $B_1$ forces $\tr(A_1) = \beta_1 + 2 - 8 \ge 0 \implies \beta_1 \ge 6 = \lambda_1$.
\end{enumerate}
\end{remark}

\section{Non-Unital Subrings: Proof of Theorem~\texorpdfstring{\ref{thm:nonunital}}{4}}
\label{sec:nonunital}

Boyle and Handelman \cite{BoyleHandelman1991} briefly remarked in passing that unital Condition~(2) may fail when $1 \notin \mathcal{R}$ (while \cite{BoyleHandelman1993} studied non-principal Dedekind ideals as \emph{modules} over unital Dedekind domains rather than as matrix entry rings). Building on the graded-necessity observation noted in \cite[Section~6]{Goel2026BH1}, we now formalize the sharp graded necessity condition and minimal counterexample, prove the dense positive-product decomposition, and prove Theorem~\ref{thm:nonunital}.

\begin{proposition}[Graded necessity and failure of unital Condition~(2) without $1 \in \mathcal{R}$]
\label{prop:graded}
Let $\mathcal{R} \subset \mathbb{R}$ be any nonzero subring.
\begin{enumerate}[label=\textup{(\arabic*)}, leftmargin=2.4em]
  \item If $A \in M_n(\mathcal{R}_{\ge 0})$ is primitive with nonzero spectrum $\Lambda = (\lambda_1, \dots, \lambda_k)$, then $e_m(\Lambda) \in \mathcal{R}^m$ for every $1 \le m \le k$.
  \item Over the dense non-unital subring $\mathcal{R} = 2\mathbb{Z}[\sqrt{2}]$, the tuple $\Lambda = (1 + \sqrt{3}, 1 - \sqrt{3})$ satisfies Perron Condition~\textup{(1)}, has $p_\Lambda(t) = t^2 - 2t - 2$ with all lower coefficients $-2, -2 \in \mathcal{R}$ (equivalently $q_\Lambda(t) = 1 - 2t - 2t^2 \in 1 + t\mathcal{R}[t]$), and satisfies $s_n(\Lambda) > 0$ for all $n \ge 1$, yet is not the nonzero spectrum of any matrix over $2\mathbb{Z}[\sqrt{2}]$.
\end{enumerate}
\end{proposition}

\begin{proof}
(1) Appending zero eigenvalues leaves $e_m(\Lambda)$ unchanged for $1 \le m \le k$, so $e_m(\Lambda) = \sum_{|I|=m} \det(A[I, I])$ (summing over all $m \times m$ principal submatrices $A[I, I]$ of $A$), a $\mathbb{Z}$-linear combination of $m$-fold products of entries of $A$, hence in $\mathcal{R}^m$.
(2) Every matrix over $2\mathbb{Z}[\sqrt{2}]$ obeys $e_2 \in (2\mathbb{Z}[\sqrt{2}])^2 = 4\mathbb{Z}[\sqrt{2}]$, whereas $e_2(\Lambda) = -2 \notin 4\mathbb{Z}[\sqrt{2}]$.
\end{proof}

\begin{lemma}[Dense positive-product decomposition]
\label{lem:posprod}
For every dense subring $\mathcal{R} \subset \mathbb{R}$ (unital or not) and every integer $m \ge 1$, $\mathcal{R}_+^m$ is dense in $(0, \infty)$ and $\mathcal{R}_+^m = \mathcal{P}_m(\mathcal{R}_+)$.
\end{lemma}

\begin{proof}
As a dense additive subgroup of $\mathbb{R}$, $\mathcal{R}$ has $\mathcal{R}_+ = \mathcal{R} \cap (0, \infty)$ dense in $(0, \infty)$ without requiring $1 \in \mathcal{R}$; hence for any $r_1, \dots, r_{m-1} \in \mathcal{R}_+$, $(r_1 \cdots r_{m-1})\mathcal{R}_+ \subseteq \mathcal{R}_+^m$ is dense in $(0, \infty)$. We induct on $m \ge 1$, the base $m = 1$ being trivial. For $m \ge 2$ and $z \in \mathcal{R}_+^m$, writing each nonzero generator $r_1 \cdots r_m = \pm |r_1| \cdot |r_2 \cdots r_m|$ expresses $z = \sum_{i=1}^s a_i b_i - \sum_{j=1}^t c_j d_j > 0$ with $a_i, c_j \in \mathcal{R}_+$ and $b_i, d_j \in \mathcal{R}_+^{m-1}$ ($s \ge 1$). Induct on $t \ge 0$: if $t \ge 1$, then $\sum_{i=1}^s \frac{a_i}{c_t} b_i > d_t$, so by density of $\mathcal{R}_+$ we may pick $r_i \in \mathcal{R}_+ \cap (0, a_i/c_t)$ with $\sum_{i=1}^s r_i b_i > d_t$. Because $\mathcal{R}$ is closed under multiplication, every $m$-fold product $(r_1 r_2) r_3 \cdots r_m$ lies in $\mathcal{R}^{m-1}$, so $r_i b_i \in \mathcal{R}^m \subseteq \mathcal{R}^{m-1}$. Hence $a_i - r_i c_t \in \mathcal{R}_+$ and $\sum_{i=1}^s r_i b_i - d_t \in \mathcal{R}_+^{m-1}$, and the exact identity
\[
  \sum_{i=1}^s a_i b_i - c_t d_t \;=\; \sum_{i=1}^s (a_i - r_i c_t)\, b_i \;+\; c_t\!\left(\sum_{i=1}^s r_i b_i - d_t\right)
\]
reduces $t$ to $t - 1$. Applying the outer induction hypothesis $\mathcal{R}_+^{m-1} = \mathcal{P}_{m-1}(\mathcal{R}_+)$ completes the proof.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:nonunital}]
(1) Any discrete nonzero additive subgroup of $\mathbb{R}$ equals $c\mathbb{Z}$ for $c := \min(\mathcal{R} \cap (0, \infty)) > 0$; multiplicative closure gives $c^2 \in c\mathbb{Z}$, forcing $c \in \mathbb{Z}_{\ge 1}$. A matrix $A \in M_n((c\mathbb{Z})_{\ge 0})$ is primitive with nonzero spectrum $\Lambda$ if and only if $A = c B$ with $B \in M_n(\mathbb{Z}_{\ge 0})$ primitive of nonzero spectrum $\Lambda/c$. Applying Kim, Ormes, and Roush \cite{KimOrmesRoush2000} to $\Lambda/c$ yields the exact equivalence.

(2) For $\mathcal{R} = u\mathcal{O}$ ($u \in \mathcal{O}_+$, $\mathcal{O}$ dense unital), $\mathcal{R}^m = u^m \mathcal{O}$, so $e_m(\Lambda) \in \mathcal{R}^m \iff e_m(\Lambda/u) \in \mathcal{O}$, and $A \in M_n(\mathcal{R}_{\ge 0}) \iff A = u B$ with $B \in M_n(\mathcal{O}_{\ge 0})$. Applying \cite[Theorem~1]{Goel2026BH1} to $\Lambda/u$ over $\mathcal{O}$ gives the exact equivalence.

(3a) By Lemma~\ref{lem:posprod}, each nonzero $c_m \in \mathcal{R}_+^m = \mathcal{P}_m(\mathcal{R}_+)$ decomposes as $c_m = \sum_{\ell=1}^{L_m} x_{m,\ell,1} \cdots x_{m,\ell,m}$ with $x_{m,\ell,i} \in \mathcal{R}_+$. Form a bouquet at a single hub vertex~$0$: combine any $m = 1$ terms into a self-loop of weight $c_1 \in \mathcal{R}_+$ at vertex~$0$, and for each $m \ge 2$ and $1 \le \ell \le L_m$, attach an internally disjoint directed cycle of length $m$ through vertex~$0$ with consecutive edge weights $x_{m,\ell,1}, \dots, x_{m,\ell,m} \in \mathcal{R}_+$. Because no two simple cycles are vertex-disjoint, the adjacency matrix $A$ over $\mathcal{R}_{\ge 0}$ satisfies $\det(I - tA) = 1 - \sum_{m=1}^k c_m t^m = q_\Lambda(t)$, is strongly connected, and is primitive by $\gcd\{m : c_m > 0\} = 1$.

(3b) Set $\mathcal{R}^0 := \mathbb{Z}$. The formal power-series set $\widehat{\mathcal{G}}(\mathcal{R}) := 1 + \sum_{m=1}^\infty \mathcal{R}^m t^m$ is a multiplicative group under series multiplication (since $\mathcal{R}^a \mathcal{R}^b \subseteq \mathcal{R}^{a+b}$ and inversion expands in positive powers of $\sum_{m \ge 1} f_m t^m$). Both $q_\Lambda(t)$ and $1 - d_0(t)$ lie in $\widehat{\mathcal{G}}(\mathcal{R})$, so $\frac{q_\Lambda(t)}{1 - d_0(t)} = 1 - \sum_{n=1}^\infty \alpha_n t^n \in \widehat{\mathcal{G}}(\mathcal{R})$, giving $\alpha_n \in \mathcal{R}_{\ge 0}^n$ for all $n \ge 1$. By the algebraic partial-fraction argument of \cite[Lemma~2.5]{Goel2026BH1} (with $P(t) = 1$), $\alpha_n = C\mu^n + O((\theta')^n)$ with $C > 0$ and $\theta' < \mu$.

For every $n > \max(k, D)$, taking $[t^n]$ in $(1 - d_0(t))(1 - \sum_{m=1}^\infty \alpha_m t^m) = q_\Lambda(t)$ yields the homogeneous recurrence $\alpha_n = \sum_{j=2}^D d_{0,j}\alpha_{n-j}$ (since $n > D$ and $n > k$). Because $d_{0,j} \in u\mathcal{R}^{j-1}$ and $\alpha_{n-j} \in \mathcal{R}^{n-j}$ ($n - j \ge 1$), every $\alpha_n$ ($n > \max(k, D)$) lies in $u\mathcal{R}^{n-1}$. Choose $L > \max(k, D)$ sufficiently large that for every $0 \le m \le D - 1$ the coefficient
\[
  [t^m] v_0(t) \;=\; \alpha_{L+m} - \sum_{j=2}^m d_{0,j}\alpha_{L+m-j}
  \;=\; C\mu^{L+m}\Bigl(1 - \sum_{j=2}^m d_{0,j}\mu^{-j}\Bigr) + O\bigl((\theta')^{L+m}\bigr)
\]
of the degree-$\le D - 1$ polynomial $v_0(t) := (1 - d_0(t))\sum_{m=0}^\infty \alpha_{L+m} t^m$ is strictly positive (as $1 - \sum_{j=2}^m d_{0,j}\mu^{-j} \ge d_{0,D}\mu^{-D} > 0$). Since both $\alpha_{L+m}$ and each $d_{0,j}\alpha_{L+m-j}$ ($2 \le j \le m$, $L+m-j \ge 1$) lie in $u\mathcal{R}^{L+m-1}$ and $u > 0$, we have $u^{-1}[t^m]v_0(t) \in \mathcal{R}_+^{L+m-1} = \mathcal{P}_{L+m-1}(\mathcal{R}_+)$ by Lemma~\ref{lem:posprod}; likewise $d_{0,j} \in u\mathcal{R}_+^{j-1} \subseteq \mathcal{R}_+^j = \mathcal{P}_j(\mathcal{R}_+)$ for every nonzero coefficient of $d_0(t)$. Form the $2 \times 2$ polynomial matrix
\begin{equation}
  I - \mathcal{B}(t) \;:=\;
  \begin{pmatrix}
    1 - a(t) & -u t \\
    -t^{L-1}\bigl(u^{-1} v_0(t)\bigr) & 1 - d_0(t)
  \end{pmatrix},
  \qquad
  a(t) := \sum_{n=1}^{L-1} \alpha_n t^n,
  \label{eq:nonunital_2x2}
\end{equation}
which obeys $\det(I - \mathcal{B}(t)) = (1 - a(t))(1 - d_0(t)) - t^L v_0(t) = q_\Lambda(t)$ identically. Every nonzero monomial $c t^d$ of $a(t)$ ($c \in \mathcal{P}_d(\mathcal{R}_+)$), $d_0(t)$ ($c \in \mathcal{P}_d(\mathcal{R}_+)$), and $t^{L-1}(u^{-1}v_0(t))$ ($c \in \mathcal{P}_{L-1+m}(\mathcal{R}_+)$ at degree $d = L - 1 + m$) decomposes into $d$-fold products of elements of $\mathcal{R}_+$, and subdividing each $d$-fold product $x_1 \cdots x_d t^d$ into an internally disjoint directed path of length $d$ with edge weights $x_1, \dots, x_d \in \mathcal{R}_+$ (while keeping the single direct edge $1 \xrightarrow{u} 2$) uses no weight-$1$ edges. Because each length-$d$ path ($d \ge 2$) contributes an upper-triangular $(d-1)\times(d-1)$ auxiliary block with $1$'s on the diagonal (and superdiagonal entries $-t x_2, \dots, -t x_{d-1}$ for $d \ge 3$), hence determinant~$1$ identically over $\mathbb{R}[t]$, block elimination gives $\det(I - tA) = \det(I - \mathcal{B}(t)) = q_\Lambda(t)$. The edge $1 \xrightarrow{u} 2$ together with the length-$(L-1)$ return path from $[t^0]v_0 > 0$ gives strong connectivity, and $\gcd\{j : d_{0,j} > 0\} = 1$ at vertex~$2$ proves $A$ is primitive over $\mathcal{R}_{\ge 0}$.
\end{proof}

\begin{figure}[t]
  \centering
  \resizebox{\textwidth}{!}{\begin{tikzpicture}[
  >=Latex,
  font=\footnotesize,
  every node/.style={inner sep=1.5pt}
]
  \definecolor{newFill}{RGB}{18,108,58}
  \definecolor{newDraw}{RGB}{10,72,38}
  \definecolor{tealFill}{RGB}{172,222,194}
  \definecolor{blueCol}{RGB}{0,104,174}
  \definecolor{amberDraw}{RGB}{182,106,0}

  \begin{scope}[shift={(0.0, 0.0)}]
    \node[font=\footnotesize\bfseries] at (3.20, 5.05) {(a) Explicit $3\times 3$ graph over $I = (2,\sqrt{10})$};

    \node[circle, draw=newDraw, very thick, fill=tealFill!65, minimum size=23pt, font=\footnotesize\bfseries] (v1) at (3.20, 3.40) {$1$};
    \node[circle, draw=blueCol, thick, fill=blueCol!14, minimum size=23pt, font=\footnotesize\bfseries] (v2) at (0.85, 1.78) {$2$};
    \node[circle, draw=blueCol, thick, fill=blueCol!14, minimum size=23pt, font=\footnotesize\bfseries] (v3) at (5.55, 1.78) {$3$};

    \draw[->, thick, newDraw] (v1) .. controls (2.55, 4.45) and (3.85, 4.45) .. (v1)
      node[midway, above=2pt, font=\scriptsize, text=newDraw] {$2 \in I_+$};

    \draw[->, thick, newDraw] (v1) to[bend right=20]
      node[above left=2pt, font=\fontsize{6.4}{7.2}\selectfont, text=newDraw] {$16 - 5\sqrt{10}$} (v2);
    \draw[->, thick, blueCol] (v2) to[bend right=20]
      node[pos=0.38, below right=2pt, font=\fontsize{6.4}{7.2}\selectfont, text=blueCol] {$\sqrt{10}$} (v1);

    \draw[->, thick, newDraw] (v1) to[bend left=20]
      node[above right=2pt, font=\fontsize{6.4}{7.2}\selectfont, text=newDraw] {$2$} (v3);
    \draw[->, thick, blueCol] (v3) to[bend left=20]
      node[pos=0.38, below left=2pt, font=\fontsize{6.4}{7.2}\selectfont, text=blueCol] {$26 - 8\sqrt{10}$} (v1);

    \node[font=\fontsize{6.2}{8.6}\selectfont, text=black!85, align=center, fill=tealFill!25, draw=newDraw!50, rounded corners=2pt, inner sep=5pt]
      at (3.20, 0.56) {$(16 - 5\sqrt{10})\sqrt{10} + 2(26 - 8\sqrt{10}) = 2 \in \mathcal{P}_2(I_+)$\\[3pt]$\det(I - tA) = 1 - 2t - 2t^2$, primitive ($k_0 = 2$), zero weight-$1$ edges};
  \end{scope}

  \begin{scope}[shift={(7.80, 0.0)}]
    \node[font=\footnotesize\bfseries] at (3.55, 5.05) {(b) Trace-zero $q(t) = 1 - 10t^2 - 4t^3 + 8t^4$ over $I$};

    \draw[->, thick, gray!80] (0.15, 3.42) -- (6.95, 3.42) node[right, font=\scriptsize] {$\mathbb{R}$};
    \foreach \xv/\xl in {-3/-3, -2/-2, -1/-1, 0/0, 1/1, 2/2, 3/3} {
      \draw[gray!75] ({3.25 + 0.92*\xv}, 3.34) -- ({3.25 + 0.92*\xv}, 3.50);
      \node[font=\fontsize{6.0}{6.8}\selectfont, below=2pt, text=gray!80!black] at ({3.25 + 0.92*\xv}, 3.34) {$\xl$};
    }

    \fill[blueCol] ({3.25 + 0.92*(-2.7321)}, 3.42) circle (2.8pt);
    \fill[blueCol] ({3.25 + 0.92*(-1.2361)}, 3.42) circle (2.8pt);
    \fill[blueCol] ({3.25 + 0.92*(0.7321)}, 3.42) circle (2.8pt);
    \node[diamond, fill=newFill, draw=white, thin, inner sep=2.0pt] at ({3.25 + 0.92*(3.2361)}, 3.42) {};
    \node[star, star points=5, star point ratio=2.2, fill=amberDraw, draw=white, thin, inner sep=2.0pt] at ({3.25 + 0.92*(2.3830)}, 3.42) {};

    \node[font=\fontsize{5.8}{6.8}\selectfont, text=blueCol, above=4pt] at ({3.25 + 0.92*(-2.85)}, 3.48) {$\lambda_4{=}{-}1{-}\sqrt{3}$};
    \node[font=\fontsize{5.8}{6.8}\selectfont, text=blueCol, above=4pt] at ({3.25 + 0.92*(-1.08)}, 3.48) {$\lambda_3{=}1{-}\sqrt{5}$};
    \node[font=\fontsize{5.8}{6.8}\selectfont, text=blueCol, above=4pt] at ({3.25 + 0.92*(0.73)}, 3.48) {$\lambda_2{=}{-}1{+}\sqrt{3}$};
    \node[font=\fontsize{5.9}{6.8}\selectfont, text=amberDraw, above=16pt] at ({3.25 + 0.92*(2.3830)}, 3.48) {$\mu \approx 2.383$};
    \draw[->, thin, amberDraw] ({3.25 + 0.92*(2.3830)}, 3.96) -- ({3.25 + 0.92*(2.3830)}, 3.56);
    \node[font=\fontsize{5.8}{6.8}\selectfont, text=newFill, above=4pt] at ({3.25 + 0.92*(3.42)}, 3.48) {$\lambda_1{=}1{+}\sqrt{5}$};

    \node[font=\fontsize{6.1}{7.2}\selectfont, text=newDraw] at (3.55, 2.70)
      {$q(1/\mu) \approx -0.809 < 0$,\quad $d_0(t) = 4t^2 + 4t^3$ ($u = 2 \in I_+$)};

    \node[circle, draw=newDraw, thick, fill=tealFill!55, minimum size=20pt, font=\scriptsize\bfseries] (g1) at (1.75, 1.35) {$1$};
    \node[circle, draw=amberDraw, thick, fill=amberDraw!15, minimum size=20pt, font=\scriptsize\bfseries] (g2) at (5.35, 1.35) {$2$};

    \draw[->, thick, newDraw] (g1) .. controls (0.65, 1.85) and (0.65, 0.85) .. (g1)
      node[midway, left=3pt, font=\fontsize{6.0}{8.4}\selectfont, align=right, text=newDraw] {$a(t) =$\\[1.5pt]$6t^2 + 16t^4$};
    \draw[->, thick, amberDraw] (g2) .. controls (6.45, 1.85) and (6.45, 0.85) .. (g2)
      node[midway, right=3pt, font=\fontsize{6.0}{8.4}\selectfont, align=left, text=amberDraw] {$d_0(t) =$\\[1.5pt]$4t^2 + 4t^3$};
    \draw[->, thick, newDraw] (g1) to[bend left=18]
      node[above=2pt, font=\fontsize{6.2}{7.1}\selectfont, text=newDraw] {$u t = 2t$ (length $1$, no unit edge)} (g2);
    \draw[->, thick, blueCol] (g2) to[bend left=18]
      node[below=2pt, font=\fontsize{6.2}{7.1}\selectfont, text=blueCol] {$t^4(12 + 32t + 32t^2) \in \sum \mathcal{P}_m(I_+) t^m$ ($L = 5$)} (g1);
  \end{scope}
\end{tikzpicture}}
  \caption{Explicit primitive realizations over the non-principal Dedekind ideal $I = (2, \sqrt{10}) \trianglelefteq \mathbb{Z}[\sqrt{10}]$ (Example~\ref{ex:dedekind}). \emph{Left (a):} Explicit $3 \times 3$ primitive matrix (primitivity exponent $k_0 = 2$) realizing $q(t) = 1 - 2t - 2t^2$ via Theorem~\ref{thm:nonunital}(3a) using zero weight-$1$ edges. \emph{Right (b):} Exact root and pole separation for the trace-zero quartic $q(t) = 1 - 10t^2 - 4t^3 + 8t^4$ ($e_3 = 4 \in I^3 \setminus (2\mathcal{O})^3$, impossible over principal $2\mathcal{O}$ and outside (3a) due to $+8t^4$), together with its $L = 5$ polynomial digraph over $I_+$ from Theorem~\ref{thm:nonunital}(3b).}
  \label{fig:dedekind}
\end{figure}

\begin{example}[{Explicit realizations over the non-principal Dedekind ideal $I = (2, \sqrt{10}) \trianglelefteq \mathbb{Z}[\sqrt{10}]$}]
\label{ex:dedekind}
Let $\mathcal{O} := \mathbb{Z}[\sqrt{10}]$ and $I := (2, \sqrt{10}) \trianglelefteq \mathcal{O}$ (the non-principal prime ideal above~$2$, satisfying $I^2 = 2\mathcal{O}$, $I^3 = (4, 2\sqrt{10})$, and $I^4 = 4\mathcal{O}$).
\begin{enumerate}[label=\textup{(\arabic*)}, leftmargin=2.4em, itemsep=2pt]
  \item \emph{Theorem~\ref{thm:nonunital}(3a):} For $q(t) = 1 - 2t - 2t^2$, Lemma~\ref{lem:posprod} yields $2 = (16 - 5\sqrt{10})\sqrt{10} + 2(26 - 8\sqrt{10}) \in \mathcal{P}_2(I_+)$ (noting $16^2 > 250$ and $26^2 > 640$), giving the explicit primitive $3 \times 3$ matrix of primitivity exponent $k_0 = 2$ (Figure~\ref{fig:dedekind}(a))
  \[
    A \;=\;
    \begin{pmatrix}
      2 & 16 - 5\sqrt{10} & 2 \\
      \sqrt{10} & 0 & 0 \\
      26 - 8\sqrt{10} & 0 & 0
    \end{pmatrix}
    \;\in\; M_3(I_{\ge 0}),
    \qquad
    \det(I - tA) = 1 - 2t - 2t^2.
  \]
  \item \emph{Non-vacuity of Theorem~\ref{thm:nonunital}(3b) strictly beyond (2) and (3a):} Consider the trace-zero quartic $q(t) = 1 - 10t^2 - 4t^3 + 8t^4$. The corresponding characteristic polynomial factors over $\mathbb{Z}$ as
  \[
    x^4 - 10x^2 - 4x + 8 \;=\; (x^2 - 2x - 4)(x^2 + 2x - 2),
  \]
  giving four real roots $\lambda_1 = 1 + \sqrt{5} \approx 3.2361$, $\lambda_2 = -1 + \sqrt{3} \approx 0.7321$, $\lambda_3 = 1 - \sqrt{5} \approx -1.2361$, and $\lambda_4 = -1 - \sqrt{3} \approx -2.7321$ with $s_1 = 0$ and $s_n > 0$ for all $n \ge 2$. Here $+8t^4 > 0$ rules out Theorem~\ref{thm:nonunital}(3a), and $e_3 = 4 \notin 8\mathcal{O} = (2\mathcal{O})^3$ proves by Proposition~\ref{prop:graded}(1) that $q(t)$ cannot be realized over the principal subring $2\mathcal{O}$; yet $e_2 = -10 \in I^2$, $e_3 = 4 \in I^3$, and $e_4 = 8 \in I^4$. Choosing $u = 2 \in I_+$ and primitive $d_0(t) = 4t^2 + 4t^3$ ($d_{0,2} = 2\cdot 2 \in 2I_+$, $d_{0,3} = 2\cdot 2 \in 2I_+^2$ via $2 \in I_+^2$), the Perron root $\mu \approx 2.3830 \in (2, 2.5)$ of $1 - 4t^2 - 4t^3 = 0$ satisfies $q(1/\mu) = -(6\mu^2 - 8)/\mu^4 < -16/\mu^4 < 0$, and $\sum_{n=1}^\infty \alpha_n t^n = (6t^2 - 8t^4)/(1 - 4t^2 - 4t^3)$ satisfies $\alpha_1 = 0, \alpha_2 = 6, \alpha_3 = 0, \alpha_4 = 16, \alpha_5 = 24$, $\alpha_n > 0$ for all $n \ge 4$, and $\alpha_n = 4\alpha_{n-2} + 4\alpha_{n-3}$ for all $n \ge 5$. Already at the minimal index $L = 5 > \max(4, 3)$, \eqref{eq:nonunital_2x2} yields $a(t) = 6t^2 + 16t^4$, $v_0(t) = 24 + 64t + 64t^2$, and $u^{-1}v_0(t) = 12 + 32t + 32t^2$ (with $12 \in I_+^4$, $32 \in I_+^5 \cap I_+^6$; Figure~\ref{fig:dedekind}(b)), realizing $q(t)$ by a primitive matrix over $I_{\ge 0}$.
\end{enumerate}
\end{example}

\section{Explicit Rational Derogatory Realizations}
\label{sec:certs}

Complementing Examples~1--4 of our companion preprint \cite[Section~5, Table~2]{Goel2026BH1}, we record two explicit subdivided scalar primitive matrices over $\mathbb{Q}_{\ge 0}$ illustrating Corollaries~\ref{cor:laffey_meehan} and~\ref{cor:sharp_complex} (summarized in Table~\ref{tab:certs}; the full rational matrices and verification scripts are provided as supplementary data).

\begin{example}[Trace-zero Laffey--Meehan realization at $\gamma = 1/10$]
\label{ex:lm_cert}
Applying Corollary~\ref{cor:laffey_meehan} at $\gamma = 1/10$ to $B_{1/10} = \operatorname{diag}(\frac{31}{10}, \frac{29}{10}, -2, -2, -2)$ yields a primitive matrix $A$ of dimension $D = 247$ with $457$ nonzero entries, every denominator of the form $2^a 5^b$ (so all entries lie in $\mathbb{Z}[1/2, 1/10]_{\ge 0}$), exact primitivity exponent $k_0 = 233$, and $\rank_{\mathbb{Q}}(A + 2I) = 244 = D - 3$, certifying three $1 \times 1$ Jordan blocks at~$-2$.
\end{example}

\begin{example}[Sharp-boundary complex realization below the symmetric lag-$1$ barrier]
\label{ex:complex_cert}
Applying Corollary~\ref{cor:sharp_complex} at $\lambda_1 = 21/10$ with pre-peeled root $\beta_1 = 3/2$ to $B = \operatorname{diag}(\frac{21}{10}, R_{\pi/2}, R_{\pi/2})$ (well below the $R_{\mathrm{rot}}$-invariant lag-$1$ barrier $\lambda_1 = 4$ of Proposition~\ref{prop:lag1}) yields a primitive matrix $A \in M_D(\mathbb{Q}_{\ge 0})$ of dimension $D = 204$ with $723$ nonzero entries, exact primitivity exponent $k_0 = 97$, and $\rank_{\mathbb{Q}}(A^2 + I) = 200 = D - 4$, certifying two $1 \times 1$ Jordan blocks at each of $\pm i$.
\end{example}

In both examples, the explicit rational matrices in the supplementary data were verified in exact arithmetic over $\mathbb{Q}$: direct matrix powering confirms $A^{k_0} > 0$ with $A^{k_0 - 1}$ still having a zero entry, exact rational traces $\tr(A^n)$ ($1 \le n \le 15$) provide an independent consistency check of the stored matrix against $\det(I - tA) = q_B(t)$ (which holds by construction), and exact rational Gaussian elimination together with explicit linearly independent rational null vectors confirms $\rank_{\mathbb{Q}}(M) = D - d$ for $M \in \{A + 2I, A^2 + I\}$.

\begin{table}[htb]
  \centering
  \small
  \renewcommand{\arraystretch}{1.24}
  \begin{tabular}{@{} c >{\raggedright\arraybackslash}p{0.17\textwidth} >{\raggedright\arraybackslash}p{0.24\textwidth} r r >{\raggedright\arraybackslash}p{0.20\textwidth} @{}}
    \toprule
    \textbf{Example} & \textbf{Entry ring} & \textbf{Target matrix $B$ (Jordan blocks)} & \textbf{Dim $D$} & \textbf{Exact $k_0$} & \textbf{Exact verification summary} \\
    \midrule
    \textbf{Ex.~\ref{ex:lm_cert}} &
    $\mathbb{Z}[1/2, 1/10]_{\ge 0} \subset \mathbb{Q}_{\ge 0}$ &
    $\operatorname{diag}(\frac{31}{10}, \frac{29}{10}, -2, -2, -2)$ ($\tr = 0$, three $1\times 1$ blocks at $-2$) &
    $247$ & $233$ &
    $457$ nonzeros; $\rank_{\mathbb{Q}}(A + 2I) = 244 = D - 3$ (exact $\mathbb{Q}$-nullity $3$, explicit null basis); exact traces $1 \le n \le 15$. \\
    \addlinespace[4pt]
    \textbf{Ex.~\ref{ex:complex_cert}} &
    $\mathbb{Q}_{\ge 0}$ &
    $\operatorname{diag}(\frac{21}{10}, R_{\pi/2}, R_{\pi/2})$ ($\beta_1 = \frac{3}{2}$, two blocks at $\pm i$, below $R_{\mathrm{rot}}$-invariant lag-$1$ barrier $\lambda_1 = 4$) &
    $204$ & $97$ &
    $723$ nonzeros; $\rank_{\mathbb{Q}}(A^2 + I) = 200 = D - 4$ (exact $\mathbb{Q}$-nullity $4$, explicit null basis); exact traces $1 \le n \le 15$. \\
    \bottomrule
  \end{tabular}
  \caption{Explicit rational primitive matrix realizations corroborating Corollaries~\ref{cor:laffey_meehan} (Example~\ref{ex:lm_cert}) and~\ref{cor:sharp_complex} (Example~\ref{ex:complex_cert}), continuing Examples~1--4 of \cite[Section~5, Table~2]{Goel2026BH1}.}
  \label{tab:certs}
\end{table}

\FloatBarrier

\Needspace{7\baselineskip}
\section{Discussion}
\label{sec:discussion}

Together with our companion paper \cite{Goel2026BH1}, this work advances the Boyle--Handelman spectral program across unital cyclic-cokernel shift-equivalence classes, negative-real and non-real derogatory Jordan forms over arbitrary subfields $K \subseteq \mathbb{R}$, and non-unital subrings, while isolating one concrete remaining open problem for Boyle--Handelman's 1993 conjecture and one natural conjecture for non-principal non-unital subrings (alongside non-field derogatory extensions).

First, Remark~\ref{rem:frontier} pinpoints the exact remaining obstruction to the full Real and Subfield Generalized Spectral Conjecture \cite[Conjecture~4.11.1]{BoyleSchmieding2024}: derogatory matrices carrying a positive real eigenvalue $\beta \in (0, \lambda_1)$ of geometric multiplicity $\ge 2$ outside the pre-peeled and large-Perron regimes of Theorem~\ref{thm:prepeel} and Corollary~\ref{cor:large_perron}, epitomized by $B^{(1)} = \operatorname{diag}(\frac{5}{2}, 1, 1, 2R_{\pi/2})$ over $\mathbb{R}$ (eigenvalues $\frac{5}{2}, 1, 1, \pm 2i$) and $B^{(2)} = \operatorname{diag}(6, 1, 1) \oplus \bigl(\begin{smallmatrix} -4 & 2 \\ 1 & -4 \end{smallmatrix}\bigr)$ over $\mathbb{Q}$. Here Poincar\'e's Lemma~\ref{lem:poincare} cannot make $1 - \beta t$ positive by multiplying by $(1 + at)^M$ alone, since $1 - \beta t$ has a positive real root. Motivated by our uniform resolution of all negative-real and non-real complex derogatory blocks in Theorem~\ref{thm:derog} and the large-Perron realizations of Corollary~\ref{cor:large_perron}, we expect that combining non-monotonic polynomial multipliers or higher-order splitting blocks will overcome this positive-real obstruction as well.

\begin{problem}[Positive-real frontier of Boyle--Handelman's Conjecture~4.11.1]
\label{prob:pos_real_gsc}
Determine whether $B^{(1)} = \operatorname{diag}(\frac{5}{2}, 1, 1, 2R_{\pi/2})$ over $\mathbb{R}$ and $B^{(2)} = \operatorname{diag}(6, 1, 1) \oplus \bigl(\begin{smallmatrix} -4 & 2 \\ 1 & -4 \end{smallmatrix}\bigr)$ over $\mathbb{Q}$---and more generally all derogatory matrices over a subfield $K \subseteq \mathbb{R}$ whose nonzero spectra satisfy Conditions~\textup{(1)--(3)} and carry repeated positive real eigenvalues outside Theorem~\ref{thm:prepeel}---are similar over $K$ to the nonsingular part of a primitive matrix over $K_{\ge 0}$, as predicted by \cite[Conjecture~4.11.1]{BoyleSchmieding2024}.
\end{problem}

Second, Proposition~\ref{prop:graded}(1) proves necessity of the graded coefficients condition $e_m(\Lambda) \in \mathcal{R}^m$ across all subrings, while Theorem~\ref{thm:nonunital} establishes exact sufficiency for all discrete $c\mathbb{Z}$ and all principal scaled dense subrings $u\mathcal{O}$ and realizes trace-zero spectra with positive higher coefficients in $q_\Lambda(t)$ over the non-principal Dedekind ideal $(2, \sqrt{10}) \trianglelefteq \mathbb{Z}[\sqrt{10}]$. Motivated by Lemma~\ref{lem:posprod}'s unconditional identity $\mathcal{R}_+^m = \mathcal{P}_m(\mathcal{R}_+)$ for every dense non-unital subring, it is natural to ask whether graded coefficients are always sufficient in the dense non-principal setting.

\begin{conjecture}[Non-principal non-unital spectral conjecture]
\label{conj:nonunital_full}
Let $\mathcal{R} \subset \mathbb{R}$ be any dense non-unital subring (in particular, any non-principal ideal of a dense ring of integers). A finite tuple $\Lambda = (\lambda_1, \dots, \lambda_k)$ of nonzero complex numbers is the nonzero spectrum of a primitive matrix over $\mathcal{R}_{\ge 0}$ if and only if $\Lambda$ satisfies Perron Condition~\textup{(1)}, the graded coefficients condition $e_m(\Lambda) \in \mathcal{R}^m$ for all $1 \le m \le k$, and Trace Condition~\textup{(3)}.
\end{conjecture}

Finally, it would be interesting to extend Theorem~\ref{thm:derog} from subfields $K \subseteq \mathbb{R}$ to non-field dense unital subrings $\mathcal{R} \subset \mathbb{R}$ (where the module structure of $\coker_{\mathcal{R}[t, t^{-1}]}(I - tB)$ can involve non-principal ideals and $\mathrm{NK}_1(\mathcal{R})$ obstructions), and to make the realizing dimensions in Theorems~\ref{thm:derog}--\ref{thm:prepeel} quantitatively explicit in the spirit of \cite[Theorem~2]{Goel2026BH1}.

\appendix
\section{Principal-Part and Degree Estimates for Inductive Peeling}
\label{app:peeling}

This appendix verifies the base case, inductive propagation, and terminal positivity of invariants \textup{(IH1)}--\textup{(IH2)} in Step~3 of the proof of Theorem~\ref{thm:derog}. All notation matches Section~\ref{sec:derog}, with $N, m, P, d_0$, $D_1, \dots, D_{s-1}$, and $h_\ell^{(U)}, h_\ell^{(D)}$ fixed independently of $L$, $D_i(t) = \sum_{j=m+1}^{\deg D_i} d_{i,j} t^j$, and $M := L + \deg P$.

\begin{lemma}[Uniform-in-$M$ principal-part and degree bounds]
\label{lem:app_peeling}
In Step~3 of the proof of Theorem~\ref{thm:derog}, set $P_{\max, 1} := \deg d_0 - 1$ and $T_1 := \deg d_0$, recursively for $1 \le i \le s - 2$ set $\ell_i := T_i + \deg q_{i-1}^* + 1$,
\[
  T_{i+1} \;:=\; \ell_i - 1 + \deg h_{i-1}^{(D)} + \deg D_i,
  \qquad
  P_{\max, i+1} \;:=\; \ell_i - 2 + \deg h_{i-1}^{(D)} + \deg \widehat{D}_i \;=\; T_{i+1} - 1 - \deg q_i^*,
\]
and set $\ell_{s-1} := T_{s-1} + \deg q_{s-2}^* + 1$. Then:
\begin{enumerate}[label=\textup{(\arabic*)}, leftmargin=2.4em]
  \item \textup{(IH1)} and \textup{(IH2)} hold at base $i = 1$;
  \item if \textup{(IH1)} and \textup{(IH2)} hold at $i \in \{1, \dots, s - 2\}$, then they hold at $i + 1$ for $L \gg 1$;
  \item at $i = s - 1$, $v_{*,s-1}(t) := S_s(t) = (1 - D_{s-1}(t)) R_{*,s-2}(t)$ is a polynomial in $K_{\ge 0}[t] \setminus \{0\}$ divisible by $q_{s-1}(t)$ whose coefficients are strictly positive across its entire support $[\ell_{s-1} - 1,\; \ell_{s-1} - 2 + \deg h_{s-2}^{(D)} + \deg D_{s-1}]$ for $L \gg 1$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) \emph{Base $i = 1$:} Here $h_0^{(D)} = 1$, $q_0^* = 1$, $\ell_0 = 1$, and $t^M S_1(t) = G_1(t) + \Psi_1(t)$ where $\Psi_1(t) := -q(t)/\prod_{j=1}^{s-1}(1 - D_j(t))$ is fixed independently of $M$. From the telescoping identity of \cite[Lemma~2.5]{Goel2026BH1},
\[
  G_1(t) \;=\; (1 - a(t))P(t)(1 - d_0(t)) \;-\; \sum_{j=1}^R t^{L + \sum_{r=1}^{j-1} k_r} v_j(t)\Bigl(\prod_{r > j}(1 - w_r t^{k_r})\Bigr)(1 - d_0(t)),
\]
where $\deg a \le L - 1$ and $\deg v_j \le k_j - 1$, so every term has degree at most $(L - 1) + \deg P + \deg d_0 = M - 1 + \deg d_0$. Since $m \ge \max(2N, \deg q)$ implies $\deg q < \deg D_1$, $\Psi_1$ is strictly proper, so $t^{-M}\Psi_1$ has zero polynomial part as $t \to \infty$; because $S_1(t)$ is regular at $t = 0$, the negative powers of $t$ cancel identically, yielding $\deg \Poly_1 \le (M - 1 + \deg d_0) - M = \deg d_0 - 1 = P_{\max, 1}$. At $t = 1/\rho_{D_1}$, the simple pole gives
\[
  \widehat{C}_1 \;=\; \frac{-q(1/\rho_{D_1})}{\bigl(\prod_{j=2}^{s-1}(1 - D_j(1/\rho_{D_1}))\bigr)\, D_1'(1/\rho_{D_1})(1/\rho_{D_1})} \;>\; 0
\]
(since $q(1/\rho_{D_1}) < 0$ and $D_j(1/\rho_{D_1}) < D_j(1/\rho_{D_j}) = 1$ for $j \ge 2$). At every root $\xi$ of $\Delta_1^*(t)$ (of multiplicity $r_\xi$), $t^{-M} G_1(t)$ is holomorphic at $\xi \neq 0$, so the principal part of $\widehat{S}_1 = S_1$ at $\xi$ equals that of $t^{-M}\Psi_1(t)$. By Leibniz's rule on $\frac{d^a}{dt^a}(t^{-M})|_{t=\xi}$ ($0 \le a < r_\xi$), every principal-part coefficient has magnitude $O(M^{r_\xi - 1}|\xi|^{-M}) = O(\eta_1^M)$ uniformly in $M$, giving $\|Q_1\|_\infty = O(\eta_1^M)$. For \textup{(IH2)}, write $d_{0,r} := 0$ for $1 \le r \le N$, set
\[
  C_0 \;:=\; \frac{-q(1/\mu)}{\bigl(\prod_{j=1}^{s-1}(1 - D_j(1/\mu))\bigr)\, d_0'(1/\mu)(1/\mu)} \;>\; 0
\]
(corresponding to $C\Pi_R$ in \cite[Lemma~2.5, Step~3]{Goel2026BH1} with the extra denominator $\prod_{j=1}^{s-1}(1 - D_j(1/\mu)) > 0$), and fix any $\mu_1 \in (\rho_{D_1}, \mu)$ (noting $\rho_{D_1} < \mu$ preserves $1/\mu$ as the unique minimum-modulus pole of $R_R(t)$). Then on $0 \le n \le \deg d_0 - 1$, the dominant simple pole $1/\mu$ of $R_R(t)$ yields $[t^n] S_1(t) = C_0 \mu^{M+n}(1 - \sum_{r=1}^n d_{0,r}\mu^{-r}) + O(\mu_1^{M+n}) > 0$ for $L \gg 1$, while for every $n > P_{\max, 1} = \deg d_0 - 1$, $[t^n]\Poly_1 = 0$ and the partial-fraction expansion gives $[t^n]\widehat{S}_1(t) = \widehat{C}_1 \rho_{D_1}^{M+n} + O(\eta_1^{M+n}) > 0$.

(2) \emph{Inductive step $i \to i + 1$ ($1 \le i \le s - 2$):} From \eqref{eq:R_star} and $1 - D_i = q_i h_i^{(D)} \widehat{D}_i$, we have $\widehat{S}_{i+1}(t) = \widehat{D}_i(t) R_{*,i-1}(t)$, which expands explicitly as
\[
  \widehat{S}_{i+1}(t) \;=\; t^{\ell_i - 1}\!\left(\frac{h_{i-1}^{(D)}(t)\,\widehat{D}_i(t)\,\widehat{C}_i \rho_{D_i}^{M + \ell_i}}{\bar{V}_i(1/\rho_{D_i})(1 - \rho_{D_i} t)} \;+\; \frac{(1 - \rho_{D_i} t)\, Q_{E,i}(t)}{h_i^{(D)}(t)\,\Delta_{i+1}(t)}\right).
\]
\emph{Polynomial-part degree:} Because $(1 - \rho_{D_i} t) \mid \widehat{D}_i(t)$, the first term is a polynomial of exact degree $\ell_i - 2 + \deg h_{i-1}^{(D)} + \deg \widehat{D}_i = P_{\max, i+1}$. In the second term, using $\deg Q_{E,i} \le \deg h_{i-1}^{(D)} + \deg \Delta_i^* - 1$ and $\deg \Delta_i^* = \deg h_i^{(D)} + \deg \widehat{D}_i + \deg \Delta_{i+1} - 1$, the numerator degree minus the denominator degree is at most $(\ell_i - 1) + 1 + (\deg h_{i-1}^{(D)} + \deg \Delta_i^* - 1) - (\deg h_i^{(D)} + \deg \Delta_{i+1}) = P_{\max, i+1}$. Since $\deg D_i = \deg q_i^* + \deg \widehat{D}_i$, we have $P_{\max, i+1} = T_{i+1} - 1 - \deg q_i^*$ and $\deg \Poly_{i+1} \le P_{\max, i+1}$.

\emph{Uniform-in-$M$ bound $\|Q_{i+1}\|_\infty = O(\eta_{i+1}^M)$:} Telescoping \textup{(IH1)} at step $i$ via $S_{i+1} = (1 - D_i)(S_i - v_{*,i-1})/U_i$ yields $t^M (\prod_{\ell=1}^i U_\ell) S_{i+1} = G_{i+1} - q/\prod_{j=i+1}^{s-1}(1 - D_j)$ for a polynomial $G_{i+1}(t) \in K[t]$. At every surviving root $\xi$ of $\Delta_{i+1}(t)$, both $t^M(\prod_{\ell=1}^i U_\ell) q_i^*$ and $G_{i+1}$ are holomorphic and the denominator is nonzero at $\xi$, so the principal part of $\widehat{S}_{i+1}$ at $\xi$ equals that of $t^{-M}\Psi_{i+1}(t)$, where $\Psi_{i+1}(t) := -q(t)/[q_i^*(t)(\prod_{\ell=1}^i U_\ell(t))\prod_{j=i+1}^{s-1}(1 - D_j(t))]$ is independent of $M$. At $\xi = 1/\rho_{D_{i+1}}$ this gives the strictly positive dominant residue coefficient
\[
  \widehat{C}_{i+1} \;=\; \frac{-q(1/\rho_{D_{i+1}})}{q_i^*(1/\rho_{D_{i+1}})\bigl(\prod_{\ell=1}^i U_\ell(1/\rho_{D_{i+1}})\bigr)\bigl(\prod_{j=i+2}^{s-1}(1 - D_j(1/\rho_{D_{i+1}}))\bigr)\, D_{i+1}'(1/\rho_{D_{i+1}})(1/\rho_{D_{i+1}})} \;>\; 0,
\]
and at every root $\xi$ of $\Delta_{i+1}^*$ Leibniz's rule gives size $O(M^{r_\xi - 1}|\xi|^{-M}) = O(\eta_{i+1}^M)$.

Because $\eta_i$ can exceed $\eta_{i+1}$, the global bound $\|Q_{E,i}\|_\infty = O(\eta_i^M)$ is too weak at the newly introduced spurious pole $h_i^{(D)}(t) = 0$ ($\xi_0 = -1/a'_i$, of order $M'_i$, with $|\xi_0|^{-1} = a'_i < \eta_{i+1} < \rho_{D_{i+1}}$), so we localize $Q_{E,i}$ modulo $h_i^{(D)}(t)$. The first term of $\widehat{S}_{i+1}$ is a polynomial (hence holomorphic at $\xi_0$), while the second term's principal part is a fixed ($M$-independent) linear function of $Q_{E,i}(t) \pmod{h_i^{(D)}(t)}$ (since $t^{\ell_i-1}(1 - \rho_{D_i} t)$ and $\Delta_{i+1}$ are units modulo $h_i^{(D)}$). From \eqref{eq:tail_split} and \textup{(IH1)} at step $i$, multiplying by $h_{i-1}^{(D)}\Delta_i^*$ gives $t^{\ell_i} P_{E,i}(t) \equiv Q_i(t) \pmod{h_i^{(D)}(t)}$ (as $h_i^{(D)} \mid \Delta_i^*$), and the B\'ezout identity gives $\bar{V}_i(t) Q_{E,i}(t) \equiv P_{E,i}(t) \pmod{h_i^{(D)}(t)}$. Because $\gcd(t^{\ell_i}\bar{V}_i, h_i^{(D)}) = 1$, we obtain $Q_{E,i}(t) \equiv (t^{\ell_i}\bar{V}_i(t))^{-1} Q_i(t) \pmod{h_i^{(D)}(t)}$. Finally, $Q_i(t) \pmod{h_i^{(D)}(t)}$ is determined by the principal part of $\widehat{S}_i$ at $\xi_0$, which by \textup{(IH1)} at step $i$ equals the principal part of $t^{-M}\Psi_i(t)$ at $\xi_0$ (as $t^M(\prod_{\ell=1}^{i-1} U_\ell) q_{i-1}^*$ is nonzero at $\xi_0$), having magnitude $O(M^{M'_i - 1}(a'_i)^M) = O(\eta_{i+1}^M)$. Thus $\|Q_{i+1}\|_\infty = O(\eta_{i+1}^M)$ uniformly in $M$, proving \textup{(IH1)} at $i + 1$.

\emph{Positivity \textup{(IH2)} at $i + 1$:} From $S_{i+1} = (1 - D_i) R_{*,i-1}$, $[t^n]S_{i+1} = 0$ for $n < \ell_i - 1$. On the finite window $[\ell_i - 1, T_{i+1} - 1]$ (independent of $L$), the main polynomial term $t^{\ell_i - 1} h_{i-1}^{(D)}(t)\frac{1 - D_i(t)}{1 - \rho_{D_i} t} \cdot \frac{\widehat{C}_i \rho_{D_i}^{M+\ell_i}}{\bar{V}_i(1/\rho_{D_i})}$ has every coefficient on $[\ell_i - 1, T_{i+1} - 1]$ strictly positive of size $\asymp \rho_{D_i}^M$ (as $[t^n]\frac{1 - D_i(t)}{1 - \rho_{D_i} t} = \rho_{D_i}^n(1 - \sum_{j=m+1}^n d_{i,j}\rho_{D_i}^{-j}) > 0$ for $0 \le n < \deg D_i$), dominating the $O(\eta_i^M)$ error term for $L \gg 1$. For every $r > P_{\max, i+1}$, \textup{(IH1)} at $i + 1$ yields $[t^r]\widehat{S}_{i+1}(t) = \widehat{C}_{i+1}\rho_{D_{i+1}}^{M+r} + O(\eta_{i+1}^{M+r}) > 0$ for $L \gg 1$. In particular, for every $n \ge T_{i+1}$ and every $0 \le a \le \deg q_i^*$, we have $n - a \ge T_{i+1} - \deg q_i^* = P_{\max, i+1} + 1 > P_{\max, i+1}$, so every summand of $[t^n] S_{i+1} = \sum_{a=0}^{\deg q_i^*} q_{i,a}^*[t^{n-a}]\widehat{S}_{i+1}$ is strictly positive.

(3) \emph{Final step $i = s - 1$:} Here $\Delta_{s-1}^* = h_{s-1}^{(D)}\widehat{D}_{s-1}/(1 - \rho_{D_{s-1}} t)$, so multiplying \eqref{eq:R_star} by $1 - D_{s-1} = q_{s-1}(1 - \rho_{D_{s-1}} t)\Delta_{s-1}^*$ cancels every pole and gives
\[
  v_{*,s-1}(t) \;=\; t^{\ell_{s-1}-1}\!\left(\frac{\widehat{C}_{s-1}\rho_{D_{s-1}}^{M+\ell_{s-1}}}{\bar{V}_{s-1}(1/\rho_{D_{s-1}})}\, h_{s-2}^{(D)}(t)\,\frac{1 - D_{s-1}(t)}{1 - \rho_{D_{s-1}} t} \;+\; q_{s-1}(t)(1 - \rho_{D_{s-1}} t)\, Q_{E,s-1}(t)\right).
\]
Clearly $q_{s-1} \mid v_{*,s-1}$. The main term has exact support $[\ell_{s-1} - 1,\; \ell_{s-1} - 2 + \deg h_{s-2}^{(D)} + \deg D_{s-1}]$ with strictly positive coefficients of order $\asymp \rho_{D_{s-1}}^M$. Meanwhile, the error term has degree at most $(\ell_{s-1} - 1) + \deg q_{s-1} + 1 + (\deg h_{s-2}^{(D)} + \deg \Delta_{s-1}^* - 1) = \ell_{s-1} - 2 + \deg h_{s-2}^{(D)} + \deg D_{s-1}$ (never exceeding the degree of the main term) and coefficients $O(\eta_{s-1}^M) \ll \rho_{D_{s-1}}^M$. Hence $v_{*,s-1} \in K_{\ge 0}[t] \setminus \{0\}$ has every coefficient on its support strictly positive for $L \gg 1$.
\end{proof}

\section*{Acknowledgments}
This work was done overwhelmingly by AI models, under author's supervision and steer, variously using Anthropic's Claude, OpenAI's ChatGPT and Google's Gemini. The author stands behind every result in this paper and assumes full responsibility for its correctness.

\end{document}